\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor}
\usepackage[bottom,flushmargin]{footmisc}
\definecolor{ink}{RGB}{22,60,96}
\usepackage[unicode,pdfauthor={Weijia Wang and Hao Zhang},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Borcherds lifts of meromorphic modular forms of half-integral weight}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=1,open,openlevel=0}
\allowdisplaybreaks[1]
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\ve}{\mathfrak e}
\newcommand{\cF}{\mathcal F}
\newcommand{\Mp}{\mathrm{Mp}_2}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\PSL}{\mathrm{PSL}_2}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\erf}{\operatorname{erf}}
\newcommand{\ISh}{I_{\mathrm{Sh}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\makeatletter
\newcommand{\firstpageaddresses}{%
  \begingroup
    \def\author##1{}%
    \def\address##1##2{\def\contactname{##1}\def\affiliation{##2}}%
    \def\email##1##2{%
      \@footnotetext{\rule{0pt}{11pt}\textsc{\contactname}%
        \quad\href{mailto:##2}{\nolinkurl{##2}}%
        \newline\affiliation}}%
    \addresses
  \endgroup
  \global\let\addresses\@empty}
\g@addto@macro\@adminfootnotes{\firstpageaddresses}
\makeatother

\title[Borcherds lifts of half-integral weight]{Borcherds lifts of meromorphic modular forms\\
of half-integral weight}

\author{Weijia Wang}
\address[Weijia Wang]{School of Mathematics, Shandong University,
  Jinan, Shandong 250100, P. R. China}
\email{weijiawang@sdu.edu.cn}

\author{Hao Zhang}
\address[Hao Zhang]{School of Mathematics, Hunan University,
  Changsha, Hunan 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}


\begin{document}

\begin{abstract}
We study the Shimura and Shintani lifts when the input has poles in the
upper half-plane. For the Shimura lift, the principal part at the cusp
gives the usual CM poles. The interior principal parts determine a
real-analytic correction to the divisor sum. We express the Laplacians of the lifts by residues.
The negative Fourier modes of the Shimura lift recover the interior principal parts after
averaging over the local sign changes at primes common to the
level and the twisting discriminant. When these are coprime the
recovery is complete. We compute the
correction to Petersson adjunction at a common CM pole and express
traces of cycle integrals by residues on the two modular curves.
For the class forms $f_{k,Q}$ we obtain a finite trace formula that
includes square indices and cycles through a CM pole. We also
evaluate the pairing with a discriminant sum $f_{k,D}$ by a higher
Green function, including coincident roots. In weight $1/2$ we
compute the correction to the twisted Borcherds
product and determine when its absolute value agrees locally with
that of a holomorphic function.
\end{abstract}

\maketitle

\section{Introduction}

The Borcherds--Shimura and Shintani lifts integrate the same theta
kernel in the variables $\tau=u+\ii v$ and $z=x+\ii y$, respectively.
Let $N\ge1$, $\Gamma=\Gamma_0(N)$, $Y_0(N)=\Gamma\backslash\HH$ and
$\cF=\SL(\ZZ)\backslash\HH$. Fix a fundamental discriminant $D_0$,
allowing $D_0=1$, and an integer $r$ with $r^2\equiv D_0\pmod{4N}$. Put
$\delta=|D_0|$ and $\kappa=k+1/2$ for an integer $k\ge1$.

For a vector-valued meromorphic modular form $F$ of weight $\kappa$
and a meromorphic cusp form $f$ of weight $2k$ on $\Gamma$, define
\begin{align}
 \Phi_k(F)(z)
 &=C_{k,D_0}\FP\int_{\cF}
      F(\tau)\cdot\overline{\Theta_k(z,\tau)}\,v^\kappa\dd\mu_\tau,
       \label{eq:lifts}\\
 \ISh(f,\tau)
 &=\frac{1}{\sqrt{N\delta}}\FP\int_{Y_0(N)}
          f(z)\Theta_k(z,\tau)y^{2k}\dd\mu_z.\label{eq:shintani}
\end{align}
For $G$ of complementary weight $2-\kappa=3/2-k$, the Millson
kernel gives the lift
\begin{equation}\label{eq:star}
 \Phi^*_{1-k}(G)(z)
 =\frac{1}{\sqrt{N\delta}}\FP\int_{\cF}
                    G(\tau)\cdot\Theta^*_k(z,\tau)\dd\mu_\tau .
\end{equation}
In weight $1/2$ the additive Borcherds lift in the normalisation of \cite{BO} is
\begin{equation}\label{eq:additive}
 \Phi_{D_0,r}(z,F)=\FP\int_{\cF}
     F(\tau)\cdot\overline{\Theta_0(z,\tau)}\,v^{1/2}\dd\mu_\tau .
\end{equation}

Here $d\mu_\tau=du\,dv/v^2$, $d\mu_z=dx\,dy/y^2$ and the dot
denotes bilinear contraction. We use $\FP$ for the circular
Cauchy principal value at a pole and for the finite part at
a cusp, as in \cite[Appendix~A]{Ell}. We use $\CT_{s=0}$ for
the Laurent constant after meromorphic continuation.
Section~\ref{sec:theta} specifies the cutoffs and the kernels
\eqref{eq:Theta} and \eqref{eq:Thetastar}. With $e(t)=\exp(2\pi\ii t)$ and
$\chi_{D_0}(n)=(\frac{D_0}{n})$, put
\begin{equation}\label{eq:constant}
 \mathfrak g_{D_0}=\sum_{a\bmod\delta}\chi_{D_0}(a)e(a/\delta),\qquad
 C_{k,D_0}=\frac{1}{2(2\ii N)^k\overline{\mathfrak g_{D_0}}} .
\end{equation}
In particular $\mathfrak g_1=1$. We use the notation of \cite{BKV}
for $\Phi_k,\Phi^*_{1-k}$ and of \cite[Definition~5.1]{AS2} for $\ISh$.

Let $\rho_N$ be the Weil representation of
$(\ZZ/2N\ZZ,b\mapsto b^2/(4N))$. Put $\varepsilon=\sgn D_0$
and write $\rho_N^+=\rho_N$ and $\rho_N^-=\rho_N^\vee$.
The forms $F,G$ on $\Mp(\ZZ)$ have types $\rho_N^\varepsilon$
and $(\rho_N^\varepsilon)^\vee$, respectively. They are
meromorphic on $\HH$ and at the cusp, and $f$ vanishes at
every cusp of $\Gamma$.

Let $c_b(m)$ and $c_{G,b}(m)$ be the Fourier coefficients of
$F$ and $G$ above their poles. For each prime $p\mid (N,D_0)$
let $\sigma_p$ change the sign on the $p$-primary part of
$\ZZ/2N\ZZ$ and fix the other parts.
Write $F^{\rm inv}$ for the average of $F$ under the group
generated by these involutions. Define $G^{\rm inv}$ similarly.
If $(N,D_0)=1$ these averages are the identity.

We use the weight $j$ Laplacian and the differential operators
\[
 \mathcal L_j=-4y^{2-j}\partial_z(y^j\partial_{\bar z}),\qquad
 \xi_j H=2\ii y^j\overline{\partial_{\bar z}H},\qquad
 R_j=2\ii\partial_z+j/y,
\]
with $z,y$ replaced by $\tau,v$ in the modular variable.
The residue in \eqref{eq:res} includes the reciprocal of the
effective stabiliser order. For $Q=[a,b,c]$ put
$Q(z,1)=az^2+bz+c$ and $Q_z=(a|z|^2+bx+c)/y$.
The geodesic $C_Q$ for $b^2-4ac>0$ is given by $Q_z=0$.

\begin{theorem}\label{thm:main}
The regularised lifts \eqref{eq:lifts}--\eqref{eq:additive}
have the following properties.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item
The lifts $\Phi_k(F)$, $\Phi^*_{1-k}(G)$ and $\Phi_{D_0,r}(z,F)$
transform on $\Gamma$ with weights $2k$, $2-2k$ and $0$,
respectively. The Shintani lift $\ISh(f)$ is real analytic of
weight $\kappa$ and type $\rho_N^\varepsilon$ on $\Mp(\ZZ)$.
The two lifts of $F$ are real analytic off the CM points
specified by its negative indices. Subtraction of the meromorphic
principal parts \eqref{eq:principal} for $k\ge1$, or the logarithmic
terms \eqref{eq:logCM} for $k=0$, leaves a real-analytic function.

\item
The lift $\Phi^*_{1-k}(G)$ is real analytic in each Weyl chamber.
On crossing $C_Q$ from $Q_z<0$ to $Q_z>0$, the term indexed
by $(h,m,Q)$ in \eqref{eq:walls} jumps by
\[
         2\chi_{D_0}(Q)c_{G,h}(-m)Q(z,1)^{k-1}.
\]
One adds all the terms on the same wall with their orientations.
On the wall the lift takes the mean of the two continuations.
Interior poles of the inputs change neither these jumps nor the
CM singularities.

\item
Off the singular sets the Laplacians are
\begin{equation}\label{eq:laplace}
\begin{aligned}
 \mathcal L_{2k}\Phi_k(F)
 &=-8\pi\ii C_{k,D_0}\sum_{\mathfrak p}
      \Res_{\mathfrak p}(F,\xi_{\kappa,\tau}\Theta_k),\\
 \mathcal L_{2-2k}\Phi^*_{1-k}(G)
 &=-\frac{8\pi\ii}{\sqrt{N\delta}}\sum_{\mathfrak p}
      \Res_{\mathfrak p}(G,R_{\kappa-2,\tau}\Theta_k^*),\\
 \mathcal L_\kappa\ISh(f)
 &=\frac{\pi\ii}{\sqrt{N\delta}}\sum_{w}
      \Res_{\Gamma,w}(f,R_{\kappa-2,\tau}\Theta_k^*),\\
 \mathcal L_0\Phi_{D_0,r}(z,F)
 &=-2\,\mathbf1_{D_0=1}\,c_0(0)
        -8\pi\ii\sum_{\mathfrak p}
      \Res_{\mathfrak p}(F,\xi_{1/2,\tau}\Theta_0).
\end{aligned}
\end{equation}
The sums run over the interior poles of the respective inputs
on their quotients. Each pole of order $a$ contributes derivatives
of the indicated kernel through order $a-1$. The right sides
extend real analytically across the singular sets.

\item
The lifts of $F$ and $G$ depend only on their invariant averages.
For $k\ge1$ the negative Fourier modes of $\Phi_k(F)$ near
infinity determine all interior principal parts of $F^{\rm inv}$.
Each such mode vanishes for all sufficiently large $y$ precisely
when $F^{\rm inv}$ is weakly holomorphic. This is also equivalent
to meromorphicity of $\Phi_k(F)$ on the modular curve.

The lift $\Phi^*_{1-k}(G)$ is holomorphic in every Weyl chamber
if and only if $G^{\rm inv}$ is weakly holomorphic. For $k=0$
the Laplacian of $\Phi_{D_0,r}(z,F)$ is constant off the CM
points if and only if $F^{\rm inv}$ is weakly holomorphic.
\end{enumerate}
\end{theorem}

For weakly holomorphic inputs, Borcherds~\cite[Theorem~14.3]{B}
realised the Shimura correspondence~\cite{Shimura} by a singular
theta integral. Li and Zemel~\cite{LZ} treated the passage to
scalar forms of general level and character. In the other direction,
Alfes-Neumann, Bringmann and Schwagenscheidt~\cite{ABS} extended
Shintani's lift~\cite{Shintani} to meromorphic cusp forms. Their
Fourier expansion expresses the effect of a pole by derivatives of
a theta kernel.

For $k\ge1$, an interior pole of $F$ can cause its coefficients
at square indices to grow like $\exp(cn^2)$. The usual Fourier
series for the Shimura lift may then diverge everywhere in $\HH$.
Unfolding \eqref{eq:lifts} gives a correction to the divisor sum
that restores convergence. Write the expansion of $F$ above
all its poles as
\[
 F_b(\tau)=\sum_{m\in\ZZ+\varepsilon b^2/(4N)}
                 c_b(m)e(m\tau),\qquad F_{-b}=(-1)^k\varepsilon F_b .
\]
Only finitely many negative indices occur. Let $M$ be the largest
$-m$ among them, with $M=0$ if there are none.

The positive Fourier coefficients of $\Phi_k(F)$ at infinity are
\begin{equation}\label{eq:divisor}
 \int_0^1 \Phi_k(F)(z)e(-jx)\dd x
 =\sum_{d\mid j}\chi_{D_0}(d)d^{k-1}
  \left\{ c_{rn}(m_n)e^{-2\pi jy}
                  +\mathcal E_{d,n}(y)\right\},
 \qquad n=j/d .
\end{equation}
Here $m_n=\delta n^2/(4N)$, $j>0$ and $Ny^2>\delta M$. The correction
$\mathcal E_{d,n}$ is given in \eqref{eq:endpoint}. An interior
pole of order $a$ contributes an incomplete Gaussian integral and
its first $a-1$ derivatives in the upper endpoint. Each brace in
\eqref{eq:divisor} must be evaluated before summing over $j$.
At a negative frequency only the correction occurs. The full
expansion, including the constant term, is given in
Theorem~\ref{thm:fourier}.

The converse in Theorem~\ref{thm:main}\textup{(iv)} concerns
the translates of the poles. At a fixed height, several poles may have the same phase on a
progression of square indices. We separate them by varying the
height as well. For CM poles the proof uses primitive binary
quadratic forms. For the other poles it uses the triviality of the
stabiliser in $\PSL(\QQ)$. At the common primes one must also
determine which components of the Weil representation are
detected by the translates. Section~\ref{sec:examples} gives a
nonzero elliptic Poincar\'e series killed by a ramified twist.

Interchanging the two integrations in the Petersson pairing of
$\Phi_k(F)$ with $f$ gives a correction at the CM points of
\eqref{eq:principal} where $f$ has a pole.
Theorem~\ref{thm:adjoint} computes this finite sum. Its logarithmic factor depends on the index $m$.
Even if the principal parts from two indices cancel at the
same point, their contributions to the pairing may survive.

Theorem~\ref{thm:reciprocity} expresses a sum of twisted cycle
integrals of $f$ as residues of $G\cdot\ISh(f)$ and of
$f\,\Phi^*_{1-k}(G)$. A pole on a geodesic requires the mean of
the two continuations in Theorem~\ref{thm:main}\textup{(ii)}.
For $p\nmid 2ND_0$ the three lifts commute with the Hecke
operators by Theorem~\ref{thm:hecke}.

We apply both identities to the class forms $f_{k,Q}$ and
their discriminant sums $f_{k,D}$ in \eqref{eq:class}. At level
one, for instance, the middle period of $f_{2,Q}$ is
$2\pi/\sqrt3$ for $Q=[1,1,1]$ and $2\pi$ for $Q=[1,0,1]$,
where the path passes through the pole. Corollary~\ref{cor:weightfour}
gives the formula for every reduced $Q$.
At arbitrary level, Theorem~\ref{thm:rational} evaluates the
combinations in \eqref{eq:reciprocity} for one class of discriminant
$d<0$ and weakly holomorphic $G$. If the nonpositive coefficients of $G$ are
rational, the result is in $\pi\QQ/\sqrt{|d|}$ for even $k$
and in $\pi\QQ$ for odd $k$. The formula includes the vertical
walls from square discriminants. For odd $k$ averaging on a wall
can change the answer.
Theorem~\ref{thm:individual} gives a convergent series for a
single trace without an auxiliary $G$. At negative indices,
Theorem~\ref{thm:green} expresses the pairing with a twisted
discriminant sum at level $N$ by a higher Green function. The common-root term cancels
against the correction in Theorem~\ref{thm:adjoint}.

We unfold the meromorphic input itself. For an elliptic
Poincar\'e series the same integral gives a disc integral at the
pole in Section~\ref{sec:series} and a Fourier expansion at
infinity in Section~\ref{sec:fourier}. This specialises the
orthogonal construction in \cite{Orth} to the two complementary
kernels in signature $(2,1)$. Unfolding \eqref{eq:additive}
gives the correction to the twisted products of Bruinier and
Ono~\cite{BO}. By
Theorem~\ref{thm:product} the corrected product has locally
the modulus of a holomorphic function precisely when
$F^{\rm inv}$ is weakly holomorphic.

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\textbf{Disclosure of AI}\par\smallskip
The authors conceived this project and developed both its main
ideas and its methods at least a year before generative AI came
into widespread use. By then, the authors had devised the proof
strategies and decided how to carry out each computation. The
authors relied on ChatGPT Astra~6.3 to work out the
details of the proofs, perform the calculations and write the
manuscript. The authors take full responsibility for the mathematical
content of this paper and will refine the exposition in a future revision.
\end{minipage}
\par

\section{Theta kernels and regularisation}\label{sec:theta}

For $D\equiv0,1\pmod4$ let $\mathcal Q_D$ be the integral
binary quadratic forms of discriminant $D$. We use the notation
of \cite{BKV,ABS}. For $Q=[a,b,c]\in\mathcal Q_D$ put
\begin{equation}\label{eq:pP}
 Q(z,1)=az^2+bz+c,\qquad Q_z=\frac{a|z|^2+bx+c}{y},
 \qquad \frac{|Q(z,1)|^2}{y^2}=Q_z^2+D .
\end{equation}
Write $\mathcal Q_{D,N,h}$ for the forms with $N\mid a$ and
$b\equiv h\pmod{2N}$. We identify the forms of level $N$ with
the dual of the ternary lattice $L_N$ in \cite[\S8]{Ell} by
\[
 X=\begin{pmatrix} b/(2N)&-a/N\\d&-b/(2N)\end{pmatrix}
 \quad\longleftrightarrow\quad Q_X=[Nd,-b,a].
\]
With $q(X)=-N\det X=b^2/(4N)-ad$, the discriminant of $Q_X$
is $4Nq(X)$. The lattice itself is
defined by $2N\mid b$. The class of $X$ is $b\bmod 2N$, the
negative of the middle coefficient of $Q_X$. Conjugation by
$\Gamma$ preserves the lattice and acts trivially on its
discriminant group. For $g=\mat{\alpha}{\beta}{c}{d'}\in\SL(\RR)$,
\[
 Q_{gXg^{-1}}(gz,1)=(cz+d')^{-2}Q_X(z,1),\qquad
 (Q_{gXg^{-1}})_{gz}=(Q_X)_z .
\]
When $Q=Q_X$ the positive and negative projections have norms
$|Q(z,1)|^2/(4Ny^2)$ and $-Q_z^2/(4N)$.

The generators $T,S$ of $\Mp(\ZZ)$ act by
\[
 \rho_N(T)\ve_b=e(b^2/(4N))\ve_b,\qquad
 \rho_N(S)\ve_b=\frac{e(-1/8)}{\sqrt{2N}}
                   \sum_{h\bmod 2N} e(-bh/(2N))\ve_h .
\]
The square root for $S$ is the principal square root of $\tau$.
Applying $S^2$ gives the parity in the introduction. The same
parity holds for $G$.

Our summation convention for the component $h\bmod 2N$ is
\begin{equation}\label{eq:sets}
  m\in\ZZ+\frac{\varepsilon h^2}{4N},\qquad
  D=4N\delta m,\qquad Q\in\mathcal Q_{D,N,-\varepsilon rh}.
\end{equation}
Thus $q(X)=\delta m$ for $Q=Q_X$. We write $\sum_{m,Q}$ when
$h$ is fixed and $\sum_Q$ when both $h$ and $m$ are fixed. The square root $\varepsilon r$ for
the lattice class gives $rn$ in \eqref{eq:divisor}. We use
the generalised genus character of \cite[\S4]{BO}. For
$Q=Q_X$ as above it is zero if $(a,b,d,D_0)>1$. Otherwise
$\chi_{D_0}(Q)=(\frac{D_0}{\ell})$ for an integer $\ell$
prime to $D_0$ represented by $[N_1a,b,N_2d]$ with $N_1N_2=N$.
This is independent of the choices and invariant under $\Gamma$.
For $D_0=1$ it is identically one. In particular
$\chi_{D_0}(-Q)=\varepsilon\chi_{D_0}(Q)$.

The Shintani and Millson theta functions are
\begin{align}
 \Theta_{k,h}(z,\tau)
 &=y^{-2k}\sqrt v\sum_{m,Q}\chi_{D_0}(Q)Q(z,1)^k
             e^{-\pi v Q_z^2/(N\delta)}e(m\tau),\label{eq:Theta}\\
 \Theta^*_{k,h}(z,\tau)
 &=v^{3/2}\sum_{m,Q}\chi_{D_0}(Q)Q_z Q(z,1)^{k-1}
             e^{-\pi v Q_z^2/(N\delta)}e(m\tau).\label{eq:Thetastar}
\end{align}
In \eqref{eq:Theta} with $k=0$ we take $Q(z,1)^0=1$, including
at the zero form. We suppress $D_0,r$ when they are fixed. These functions have
weights $\kappa$ and $\kappa-2$ in $\tau$ and type
$\rho_N^\varepsilon$. Indeed, for the lattice $\delta L_N$
with form $q/\delta$, $Q(z,1)$ is a complex isotropic linear
form in the positive plane and $Q_z$ is a linear coordinate on
the negative line. Their indicated products are harmonic in
each set of variables. The theta transformation formula
\cite[Theorem~4.1]{B} gives the two weights. The projection
to \eqref{eq:sets} with coefficients $\chi_{D_0}(Q)$ is the
adjoint of the intertwiner in \cite[Proposition~3.2]{AE}, after
conjugating the representations since \cite{AE} uses $N\det X$.
See also \cite[Proposition~6.1]{AS}. In $z$ the function
$\overline{\Theta_k}$ has weight $2k$ and $\Theta_k^*$ has
weight $2-2k$.

The involutions $\sigma_p$ preserve the finite quadratic form,
hence commute with the two Weil representations. For odd
$p\mid (N,D_0)$ the congruence for $r$ forces $p\parallel N$
and $p\mid r$. If $2\mid (N,D_0)$ then $2\parallel N$ and
$r$ is even. Indeed $D_0/4$ is $2$ or $3$ modulo $4$, so
$4\mid N$ is impossible. In both cases $r\sigma_p h=rh$
modulo $2N$. The summation sets in \eqref{eq:sets} coincide for
$h$ and $\sigma_p h$. Thus both kernels are invariant under
these sign changes. Also $\sigma_p(rn)=rn$, so taking the
invariant average does not change the sampled components.

The measures in \eqref{eq:lifts}--\eqref{eq:additive} include
no factor for the ineffective centre.
At $N=1$, $\varepsilon=(-1)^k$, the scalar lift
$\Phi_{k,D_0}(f,\tau)$ of \cite[(1.3)]{ABS} is
\begin{equation}\label{eq:scalarSh}
 \Phi_{k,D_0}(f,\tau)
       =\frac{\sqrt\delta}{2}\sum_{h\bmod2}\ISh(f,4\tau)_h .
\end{equation}
Indeed $v$ is replaced by $4v$ and the two residue classes
exhaust the forms of discriminant $4\delta m$ with nonzero
genus character. The factor two comes from $\sqrt{4v}$.

At $N=1$ the nonzero scalar cases have
$\varepsilon=(-1)^k$. As in \eqref{eq:scalarSh}, the plus-space
form corresponding to $F$ is
$F_0(4\tau)+F_1(4\tau)$, with indices $j\equiv0,\varepsilon
\pmod4$. The inverse separates the two residue classes and
rescales $\tau$. These finite translation formulas, as in
\cite[Theorem~2.4]{LZ}, still hold for meromorphic forms by
continuation from a high cusp. In particular the index sampled
on the scalar side is $|D_0|n^2$. Formula \eqref{eq:endpoint}
uses the poles of the separated components. The expansion in
residue classes at the cusp alone need not converge down to
any of these poles.

Write $X_{\mathfrak p}(\tau)=(\tau-\mathfrak p)/(\tau-\bar{\mathfrak p})$
and let $\omega_{\mathfrak p}$ be the effective stabiliser order.
At each interior pole $\mathfrak p$ remove
$|X_{\mathfrak p}(\tau)|<\eta_{\mathfrak p}$, with independent
radii. At a cusp of width one truncate at height $T$ and first
integrate over a full period. We write $\FP_T$ for the term
independent of $T$ and $\log T$. In a Petersson pairing
$\FP(A,B)_\ell$ the measure is unnormalised and the weight
factor is the $\ell$-th power of the imaginary part.
Appendix~\ref{app:local} treats two poles at the same point
and the order of the limits in Section~\ref{sec:adjunction}.

Let $A$ be meromorphic and $U$ smooth, of complementary weights
and dual types, so that $B=A\cdot U$ gives an invariant
differential $B(\tau)\dd\tau$. Define the local residue pairing by
\begin{equation}\label{eq:res}
 \Res_{\mathfrak p}(A,U)
 =\frac{1}{\omega_{\mathfrak p}}\sum_{a\ge1}
         [(\tau-\mathfrak p)^{-a}]A\cdot
         \frac{\partial_\tau^{a-1}U(\mathfrak p)}{(a-1)!}.
\end{equation}
The dot denotes bilinear contraction. On $Y_0(N)$ we write
$\Res_{\Gamma,w}(f,U)$, or $\Res_w(f,U)$ at level one.
For holomorphic $U$ the pairing gives the ordinary residue of
$B(\tau)\dd\tau$ divided by $\omega_{\mathfrak p}$.
Compare \cite[(A.53)]{BKSZ}, where the Eichler integral of
the second form occurs in the differential.

The residue in \eqref{eq:res} is the coefficient of
$(\tau-\mathfrak p)^{-1}(\bar\tau-\bar{\mathfrak p})^0$
in $B$, divided by $\omega_{\mathfrak p}$. Stokes' formula
\cite[Appendix~A.3]{Ell} gives
\begin{equation}\label{eq:Stokes}
 \FP\int_{\cF}\partial_{\bar\tau} B\dd u\dd v
  =\frac{\ii}{2}\FP_T\int_0^1 B(u+\ii T)\dd u
         -\pi\sum_{\mathfrak p}\Res_{\mathfrak p}(A,U).
\end{equation}
The derivative on the left is taken off the poles. The sign follows
from $d(B\,d\tau)=2\ii\partial_{\bar\tau}B\,du\wedge dv$ and the
clockwise orientation of the holes. For $\Gamma$ one sums the
top edges in their cusp coordinates.

On compact truncations the Gaussian series and all their derivatives
converge normally, also after a small complexification of the real
variables. Hence the bounds in \cite[Lemma~A.1]{Ell} apply
also to derivatives of the kernels. We give the estimates at
the cusps when we unfold each integral.

\section{CM points and geodesics}\label{sec:singularities}

For $D<0$ let $z_Q$ be the root in $\HH$ of $Q(z,1)=0$.
For $D>0$ let $C_Q=\{z\in\HH\mid Q_z=0\}$. In all sums in
\eqref{eq:sets} both signs of the form are counted across the
components.

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)--(iii)}]
The transformation laws follow from Section~\ref{sec:theta}
since the same cutoffs apply before and after transformation.
We first treat the lifts to $\Gamma$. For $k\ge1$ the singular
part of $\Phi_k(F)$ near $w$ is
\begin{equation}\label{eq:principal}
 C_{k,D_0}(k-1)!\left(\frac{N\delta}{\pi}\right)^k
 \sum_{\substack{h,m,Q\\m<0,\ z_Q=w}}
                \frac{\chi_{D_0}(Q)c_h(m)}{Q(z,1)^k}.
\end{equation}
For $k=0$ the logarithmic part of $\Phi_{D_0,r}(z,F)$ at $w$ is
\begin{equation}\label{eq:logCM}
 -\sum_{\substack{h,m,Q\\m<0,\ z_Q=w}}
        \chi_{D_0}(Q)c_h(m)\log|Q(z,1)|^2 .
\end{equation}
Near $w$ the discontinuous part of $\Phi^*_{1-k}(G)$ is
\begin{equation}\label{eq:walls}
 \sum_{\substack{h,m,Q\\m>0,\ w\in C_Q}}
   \chi_{D_0}(Q)c_{G,h}(-m)Q(z,1)^{k-1}\sgn Q_z .
\end{equation}
Above the last pole, horizontal integration in \eqref{eq:lifts}
retains the index $m$. The resulting tail, apart from
$C_{k,D_0}\chi_{D_0}(Q)c_h(m)$, is
\[
 \left(\frac{\overline{Q(z,1)}}{y^2}\right)^k
 \int_{v_0}^\infty v^{k-1}
              \exp\left(-\frac{\pi v|Q(z,1)|^2}{N\delta y^2}\right)\dd v .
\]
Extending the integral down to zero gives \eqref{eq:principal}
when $Q(w,1)=0$. Its integral from zero to $v_0$ is real analytic.
For $k=0$ the same calculation in \eqref{eq:additive} gives
$\int_{v_0}^\infty e^{-Av}dv/v$ at each nonzero vector, with
$A=\pi|Q(z,1)|^2/(N\delta y^2)$. Adding $\log A$ leaves an
analytic function of $A$ at zero, giving \eqref{eq:logCM}.
The zero vector contributes only for $D_0=1$. Its upper
cutoff term is $c_0(0)\log T$, independent of $z$.

For \eqref{eq:star} the matched index is $-m$, and the
corresponding integral is
\[
 \frac{Q_z}{\sqrt{N\delta}}\int_{v_0}^\infty
      v^{-1/2} e^{-\pi v Q_z^2/(N\delta)}\dd v
 =\sgn Q_z-\erf\left(\sqrt{\frac{\pi v_0}{N\delta}}\,Q_z\right).
\]
For $k\ge1$ the zero vector contributes to neither kernel.
The sign at zero gives the mean on a wall, also at intersections
when it is taken separately for each incident form.

To justify the subtractions, the majorant
$q(X)+Q_z^2/(2N)$ is positive definite uniformly on a compact
set of $z$. The bounds $m\ge-M$ in the first integral and
$m\le M_G$ in the second, where $M_G$ is defined for $G$ in
the same way as $M$ for $F$, leave only finitely many vectors
with bounded exponential rate. For all other vectors, the relevant
rate is bounded below by a positive multiple of the majorant.
The Fourier coefficients of either input at index $m$ are
$O(e^{2\pi v_1 m})$ for any $v_1$ above the poles. Taking $v_0$
large in comparison with $v_1$ proves normal convergence of the
remaining tails and their local complexifications. The same
argument proves local finiteness of the walls and CM points.
In particular the jumps across a wall from $Q_z<0$ to
$Q_z>0$ are twice the corresponding polynomials in
\eqref{eq:walls}, with orientations taken into account.

For $k\ge1$ the two first derivatives off these sets are
\begin{align}
 \xi_{2k}\Phi_k(F)(z)
 &=4\pi\ii\,\overline{C_{k,D_0}}
   \sum_{\mathfrak p}\overline{\Res_{\mathfrak p}
        \left(F,v^{\kappa-2}\overline{\Theta^*_k}\right)},
                                                \label{eq:dS}\\
 \xi_{2-2k}\Phi^*_{1-k}(G)(z)
 &=\frac{4\pi\ii}{\sqrt{N\delta}}\sum_{\mathfrak p}
              \overline{\Res_{\mathfrak p}(G,\Theta_k)}.
                                                \label{eq:dstar}
\end{align}
In particular the right sides extend real analytically across
every CM point and every wall.
These identities follow from \eqref{eq:pP} and
\[
 \partial_{\bar z}\frac{\overline{Q(z,1)}}{y^2}
       =-\frac{\ii Q_z}{y^2},\qquad
 \partial_{\bar z}Q_z=-\frac{\ii Q(z,1)}{2y^2}.
\]
In fact, differentiating the two kernels gives
\begin{align*}
 y^2\partial_{\bar z}
      \left(v^{\kappa-2}\overline{\Theta_k}\right)
 &=-2 y^{2-2k}
        \partial_{\bar\tau}\left(v^{\kappa-2}\overline{\Theta^*_k}\right),\\
 y^2\partial_{\bar z}\left(v^{-2}\Theta^*_k\right)
 &=-2y^{2k}\partial_{\bar\tau}\Theta_k .
\end{align*}
Multiplication by $F$ or $G$ brings the input inside
$\partial_{\bar\tau}$ on the punctured domain. The top integrals
in \eqref{eq:Stokes} decay off the exceptional sets, by the same
matching of indices. By \eqref{eq:Stokes} each integrated
$\bar\tau$-derivative gives $-\pi$ times the residue sum.
Conjugating and multiplying by $2\ii y^{2k-2}$ and
$2\ii y^{-2k}$, respectively, gives \eqref{eq:dS} and
\eqref{eq:dstar}. The conjugates of the two kernel identities read
\begin{align*}
 y^{2k}\partial_z\Theta_k&=\ii R_{\kappa-2,\tau}\Theta^*_k,\\
 y^{2-2k}\partial_z\overline{\Theta_k^*}
   &=-2v^2\partial_\tau\overline{\Theta_k}.
\end{align*}
By \eqref{eq:dS} we have
\[
 y^{2k}\partial_{\bar z}\Phi_k(F)
   =2\pi C_{k,D_0}\sum_{\mathfrak p}
             \Res_{\mathfrak p}(F,v^{\kappa-2}\overline{\Theta_k^*}).
\]
Apply $-4y^{2-2k}\partial_z$ and use
$2\ii v^\kappa\partial_\tau\overline{\Theta_k}
=\xi_{\kappa,\tau}\Theta_k$. This gives the first Laplacian.
Likewise \eqref{eq:dstar} gives
\[
 y^{2-2k}\partial_{\bar z}\Phi^*_{1-k}(G)
    =\frac{2\pi}{\sqrt{N\delta}}\sum_{\mathfrak p}
                             \Res_{\mathfrak p}(G,\Theta_k).
\]
Applying $-4y^{2k}\partial_z$ gives the second.

For \eqref{eq:shintani}, the positive definite majorant and its
inverse in a scaled $z$-cusp have entries of polynomial growth
in the height. Thus the kernel and its derivatives grow at most
polynomially there, locally uniformly also after complexifying the
real coordinates of $\tau$. The decay of $f$ and Taylor subtraction
in its polar discs give real analyticity in $\tau$. The second
kernel identity above for $\partial_{\bar z}$ gives, by Stokes
in $z$ and vanishing of the cusp integrals,
\begin{equation}\label{eq:dSh}
 \partial_{\bar\tau}\ISh(f,\tau)
   =\frac{\pi}{2\sqrt{N\delta}\,v^2}
         \sum_{w\bmod\Gamma}\Res_{\Gamma,w}
                                  \big(f,\Theta^*_k(\cdot,\tau)\big).
\end{equation}
Since $2\ii v^{2-\kappa}\partial_\tau(v^{\kappa-2}U)
=R_{\kappa-2,\tau}U$, this proves the third Laplacian identity.

For the additive lift the kernel satisfies
\begin{equation}\label{eq:heat0}
 \mathcal L_{0,z}\big(v^{-3/2}\overline{\Theta_0}\big)
      =8\ii\partial_{\bar\tau}\big(\xi_{1/2,\tau}\Theta_0\big).
\end{equation}
To verify this, set $s=Q_z$, $a=\pi/(N\delta)$ and omit the
genus character. Then $4y^2|\partial_zs|^2=s^2+D$ and
$4y^2\partial_z\partial_{\bar z}s=2s$. The summand on the left
before applying the Laplacian is $v^{-1}e^{-avs^2}e(-m\bar\tau)$.
The corresponding summand of $\xi_{1/2,\tau}\Theta_0$ is
\[
       (1/2-avs^2)e^{-avs^2}e(-m\bar\tau).
\]
Using $aD=4\pi m$, both sides of \eqref{eq:heat0} give
\[
       \big(6as^2+2aD-4a^2vs^2(s^2+D)\big)e^{-avs^2}e(-m\bar\tau).
\]
The identity also holds for the zero vector.

Apply \eqref{eq:heat0} on the truncated domain. At each interior
hole the Taylor coefficients of the kernel and their $z$-derivatives
are locally uniform in $z$. The matched nonzero cusp terms decay
exponentially off the CM points, with all fixed derivatives,
by the majorant estimate above. The term $c_0(0)\log T$ in the
untwisted case is killed by $\mathcal L_0$. Thus this operator
commutes with the finite part. Since $F$ is holomorphic on the
punctured domain, \eqref{eq:Stokes} gives
\begin{align*}
 \mathcal L_0\Phi_{D_0,r}(z,F)
 ={}&-4\FP_T\int_0^1
        (F\cdot\xi_{1/2,\tau}\Theta_0)(u+\ii T)\dd u\\
    &-8\pi\ii\sum_{\mathfrak p}
                 \Res_{\mathfrak p}(F,\xi_{1/2,\tau}\Theta_0).
\end{align*}
Only the zero vector has constant term on the top edge, namely
$\mathbf1_{D_0=1}c_0(0)/2$. This proves the last line of \eqref{eq:laplace}.
In particular, if the principal part of $F$ at $\mathfrak p$
is $\sum_{j=1}^a A_{-j}(\tau-\mathfrak p)^{-j}$, its contribution is
\[
 -\frac{8\pi\ii}{\omega_{\mathfrak p}}\sum_{j=1}^a
       \frac{A_{-j}}{(j-1)!}\cdot
       \left.\partial_\tau^{j-1}
           (\xi_{1/2,\tau}\Theta_0(z,\tau))\right|_{\tau=\mathfrak p}.
\]
All four residue formulas use only finitely many derivatives of
normally convergent theta series. Hence the right sides extend
real analytically as asserted.
\end{proof}

The Weyl chambers for $\Phi^*_{1-k}(G)$ are the connected components of
the complement of the contributing geodesics. For $\Phi_k(F)$ the
positive ray of the one-dimensional cusp lattice has no interior
wall. The change in a Fourier expansion on crossing a CM height
is described in \eqref{eq:crossing} below.

\section{Meromorphic Poincar\'e series}\label{sec:series}

For a unitary type $\rho$ write
\[
 (A|_{\ell,\rho}(g,\phi))(\tau)
   =\phi(\tau)^{-2\ell}\rho(g,\phi)^{-1}A(g\tau).
\]
We impose the central relation required by the weight. Write
$\Gamma'=\SL(\ZZ)$ for the half-integral weights and $\Gamma'=\Gamma$
for the integral weights, and let $\bar\Gamma'$ be its image in
$\PSL(\RR)$.
Following Bringmann, Jenkins and Kane~\cite[(4.1)]{BJK}, set
\[
 \psi_{\ell,n}^{\mathfrak z}(\tau)
       =(\tau-\bar{\mathfrak z})^{-\ell} X_{\mathfrak z}(\tau)^n .
\]
We take the principal branch. Petersson's meromorphic series is
\begin{equation}\label{eq:ellP}
 \Psi_{\ell,-a}^{\mathfrak z}(\tau)A
   =\sum_{\gamma\in\Gamma'}
          (\psi_{\ell,-a}^{\mathfrak z} A)|_{\ell,\rho}\gamma,\qquad a\ge1 .
\end{equation}
In \eqref{eq:ellP} each matrix is lifted once and both central signs
are counted. After averaging over the effective stabiliser we
may take an invariant seed. Its elliptic principal part is
$2\omega_{\mathfrak z}\psi_{\ell,-a}^{\mathfrak z} A$. At a cusp scaled
to width one the parabolic series is
\[
 P_{\ell,m}(\tau)A
  =\sum_{\gamma\in\bar\Gamma'_\infty\backslash\bar\Gamma'}
           (e(m\tau)A)|_{\ell,\rho}\gamma,\qquad
                        \rho(T)A=e(m)A.
\]

\begin{proposition}\label{prop:unfoldP}
For $\ell>2$ these series span the meromorphic forms of weight
$\ell$ and the specified type. In particular, if $k\ge2$ the lift
of \eqref{eq:ellP} at $\ell=\kappa$ is
\begin{equation}\label{eq:disc}
 \frac{8 C_{k,D_0}}{(2\ii\Im\mathfrak z)^\kappa}
 \FP\int_{|t|<1}
 \frac{(1-t)^\kappa}{t^a}\,
 A\cdot\overline{\Theta_k(z,\tau)}\,v^\kappa
                  \frac{\dd\Re t\dd\Im t}{(1-|t|^2)^2},
 \qquad \tau=\frac{\mathfrak z-t\bar{\mathfrak z}}{1-t}.
\end{equation}
For the parabolic series the corresponding integral is
\begin{equation}\label{eq:parabolic}
 C_{k,D_0}\sum_{h,Q}A_h\chi_{D_0}(Q)
 \left(\frac{\overline{Q(z,1)}}{y^2}\right)^k
  \int_0^\infty v^{k-1}e^{-\pi v|Q(z,1)|^2/(N\delta y^2)}\dd v .
\end{equation}
Here $h$ runs over the components with $A_h\ne0$ and $Q$ satisfies
\eqref{eq:sets} for the index $m$ of the seed. The sum is
integrated with a common lower cutoff. These formulas hold off the CM points of the input.
\end{proposition}

\begin{proof}
Away from the orbit of $\mathfrak z$, the inverse powers of
$X_{\mathfrak z}$ are uniformly bounded on translates of a
compact set. Since
$1-X_{\mathfrak z}(\tau)=2\ii\Im\mathfrak z/(\tau-\bar{\mathfrak z})$,
summing over translations leaves a convergent majorant from the
bottom rows, of exponent $\ell>2$. In a cusp the translation
sum for bottom row $(0,1)$ is $O(v^{1-\ell})$. The other rows
give the same bound by summing $|c\tau+d|^{-\ell}$ over $d$
and then over $c\ne0$. Thus \eqref{eq:ellP} vanishes at every
cusp and has precisely the prescribed elliptic principal part.
In the parabolic series the exponential is bounded on the
nonincident rows near the cusp, even for $m<0$. Subtracting the
elliptic principal parts and the nonpositive cusp terms therefore
leaves a cusp form. Pairing with $P_{\ell,m}A$ for $m>0$ extracts
its $m$-th coefficient against $A$, up to
$\Gamma(\ell-1)/(4\pi m)^{\ell-1}$. The positive-index series
span the finite-dimensional cusp space.

For fixed $z$, $v^{\kappa/2}\|\Theta_k(z,\tau)\|$ is invariant
and bounded, since $k>0$ and the zero vector drops out.
Unfold on the compact truncation and put $t=X_{\mathfrak z}(\tau)$.
The invariant measure becomes $4\,d\Re t\,d\Im t/(1-|t|^2)^2$,
and $v=\Im\mathfrak z(1-|t|^2)/|1-t|^2$. The $2\omega_{\mathfrak z}$ stabiliser terms times the sector
integral give twice the disc integral. Near zero the
angular integral of the smooth factor against $e^{-\ii a\arg t}$
is $O(|t|^a)$. At the outer boundary the radial majorant is a
constant times $(1-|t|^2)^{\kappa/2-2}$. This proves
\eqref{eq:disc} and justifies removing the other excisions.
For the strip the corresponding majorant near zero is
$v^{\kappa/2-2}$. At infinity the full horizontal integral selects
the forms of discriminant $4N\delta m$. These bounds justify
unfolding by \cite[Appendix~A.4]{Ell} and give \eqref{eq:parabolic}.
\end{proof}

For a simple elliptic pole the Laurent coefficient of the series
at its centre is $2\omega_{\mathfrak z}(2\ii\Im\mathfrak z)^{1-\ell}A$.
For the Shintani lift the same disc calculation uses
$\Theta_k(z,\tau)y^{2k}/\sqrt{N\delta}$ in the $z$ variable.
For the complementary lift the corresponding kernel in $\tau$
is $\Theta_k^*(z,\tau)/\sqrt{N\delta}$. For small
weights the following device keeps the input meromorphic.

\begin{lemma}
For any of the three lifts, an input of weight $w\le2$ is a
finite linear combination of quotients of the preceding Poincar\'e
series by a common holomorphic modular form. The disc and strip
unfoldings apply with the same divisor in the integrand.
\end{lemma}
\begin{proof}
Choose a product $g$ of $s$ factors
$(E_4^3+\lambda E_6^2)/(1+\lambda)$ with distinct generic
$\lambda\ne0,-1$ and $\ell=w+12s>2$. The valence formula gives
one simple zero on the ordinary locus for each factor. These
zeros can be chosen disjoint from the poles. At all cusps $g$
has nonzero constant term in the scaled coordinate. Apply the
spanning argument to the input multiplied by $g$ and divide
by $g$.

In each unfolded integral the smooth kernel divided by $g$ has
only additional simple poles. After removing the automorphy factor,
its norm has uniformly bounded integral on hyperbolic balls of
fixed small radius. This follows from local integrability at the
simple poles and exponential decay in the reduced cusp for the
two half-integral inputs. For the Shintani integral the theta
series has at most polynomial growth at the cusps, by the
positive-definite Gaussian in \eqref{eq:Theta}. Increasing $s$
if needed makes the invariant norm bounded there. More explicitly,
for a kernel $K$ paired bilinearly with the input the invariant
norm after division is $v^{-\ell/2}|K/g|$ in the integration
variable. A band $a<1-|t|^2<2a$ or $a<v<2a$ in the strip is
covered by $O(1/a)$ such balls. Its contribution is
$O(a^{\ell/2-1})$. At the top of the strip expand $1/g$ in its
convergent cusp expansion before horizontal integration.
This proves the assertion, with cancellation at the auxiliary
zeros in the original sum.
\end{proof}

We next compute the horizontal periods entering the second
unfolding. For any component $A$ and allowed index $m$, write
$c_A(m;v)$ for the distribution
\[
 \varphi\longmapsto
 \FP\int_{\ZZ\backslash\HH}
          A(\tau)e(-m\tau)\varphi(v)\dd u\dd v,\qquad
                           \varphi\in C_c^\infty(\RR_{>0}).
\]
For a pole $\mathfrak p$ of height $h_{\mathfrak p}$ put
$\beta_{\mathfrak p,a}(A,m)=[(\tau-\mathfrak p)^{-a}]
(A(\tau)e(-m\tau))$. These are ordinary Laurent coefficients on
the translation cylinder. There is no stabiliser factor here.

For a component $A$ of weight $\ell$ write
$A(\tau)=(\tau-\bar{\mathfrak p})^{-\ell}
\sum_n c_{A,\mathfrak p}(n)X_{\mathfrak p}(\tau)^n$.
In terms of the elliptic coefficients,
\begin{equation}\label{eq:ellLaurent}
 \beta_{\mathfrak p,a}(A,m)=e(-m\mathfrak p)
 \sum_{n\ge a} c_{A,\mathfrak p}(-n)
 \sum_{j=a}^n\binom{n-\ell}{n-j}
   (2\ii h_{\mathfrak p})^{j-\ell}
                 \frac{(-2\pi\ii m)^{j-a}}{(j-a)!}.
\end{equation}
Indeed the term of index $-n$ has factor
$(\tau-\mathfrak p)^{-n}(2\ii h_{\mathfrak p}+\tau-\mathfrak p)^{n-\ell}$.
The binomial expansion gives the coefficient of order $j$,
and the exponential supplies the remaining $j-a$ powers.
For \eqref{eq:ellP} at its centre only one negative elliptic
index occurs. Its coefficient is $2\omega_{\mathfrak z}$ times
the corresponding component of the invariant seed.

\begin{lemma}\label{lem:periods}
With $c_A(m)$ the coefficient above the poles,
\begin{equation}\label{eq:period}
 c_A(m;v)=c_A(m)+2\pi\ii
   \sum_{\mathfrak p\bmod\ZZ}\sum_{a\ge1}
   \frac{(\ii/2)^{a-1}}{(a-1)!}\,
    \beta_{\mathfrak p,a}(A,m)\,
                  \partial_v^{a-1}\mathbf1_{v<h_{\mathfrak p}} .
\end{equation}
\end{lemma}
\begin{proof}
Integrating around a rectangle from a regular height to one above
the poles gives the step terms with $a=1$. At a pole,
\cite[Lemma~A.1]{Ell} gives
\[
 \FP\,(\tau-\mathfrak p)^{-a}
 =\frac{(-1)^{a-1}}{(a-1)!}
     \partial_\tau^{a-1}(\tau-\mathfrak p)^{-1}
\]
as distributions.
On a compact band subtract the polar parts using translates of
$\pi\cot(\pi(\tau-\mathfrak p))$ and its derivatives. Its period
is $2\pi\ii(\mathbf1_{v<h_{\mathfrak p}}-1/2)$, and
$\partial_\tau$ acts on periods by $-(\ii/2)\partial_v$.
The remaining holomorphic period is constant. Comparison with
the rectangle proves \eqref{eq:period}, as in
\cite[Lemma~6.1]{Ell}.
\end{proof}

For example the double coefficient contributes
$\pi\beta_{\mathfrak p,2}(A,m)\delta_{h_{\mathfrak p}}$ in
addition to the jump coming from $\beta_{\mathfrak p,1}(A,m)$.
Ordinary periods on the intervals between the heights would
miss this term.

\section{The Fourier expansion of the Shimura lift}\label{sec:fourier}

For $j\in\ZZ$ and $h>0$ define
\begin{equation}\label{eq:I}
 I_{k,j}(h,y)=\sqrt N\,y
 \left.\partial_t^k\right|_{t=0}\int_0^h
 \exp\left(\frac t2-\frac{\pi Ny^2}{v}
               -\frac{\pi v}{N}\left(j-\frac{t}{4\pi y}\right)^2\right)
                     \frac{\dd v}{v^{3/2}} .
\end{equation}
For $j\ne0$ the complete integral is
\begin{equation}\label{eq:complete}
 I_{k,j}(\infty,y)=
 \begin{cases}
 e^{-2\pi j y},& j>0,\\
 0,&j<0
 \end{cases}
 \qquad (k\ge1).
\end{equation}
Formula \eqref{eq:erfc} in Appendix~\ref{app:gaussian} expresses
the incomplete integral by the complementary error function. For $d\ge1$, $n\in\ZZ$, set
\begin{equation}\label{eq:endpoint}
 \mathcal E_{d,n}(y)=2\pi\ii
 \sum_{\mathfrak p\bmod\ZZ}\sum_{a\ge1}
 \frac{(-\ii/2)^{a-1}}{(a-1)!}\,
 \beta_{\mathfrak p,a}(F_{rn},m_n)
 \left.\partial_h^{a-1} I_{k,dn}(\delta h/d^2,y)
                                      \right|_{h=h_{\mathfrak p}} .
\end{equation}
The derivatives act on the whole function of $h$, including
the rescaling $\delta/d^2$. Formula \eqref{eq:ellLaurent}
computes each summand from the elliptic principal part of $F$
at $\mathfrak p$.

For the untwisted zero orbit use the unary theta series
\begin{equation}\label{eq:unary}
 \theta_{N,j}(\tau)=\sum_{n\in\ZZ}
 e\left(\frac{n^2\tau}{4N}\right)\ve_n
 \left.\partial_t^j\exp\left(-\ii nt+\frac{Nt^2}{4\pi v}\right)
                                                        \right|_{t=0}.
\end{equation}
If $D_0=1$ and $r$ is any square root of $1$ modulo $4N$, the
notation $F^{(r)}$ means the vector with components $F_{rh}$.
Put
\begin{equation}\label{eq:zero}
 A_k(F)=
 \begin{cases}
 \sqrt N\,C_{k,1}\FP(F^{(r)},\theta_{N,k})_\kappa,& D_0=1,\\
 0,&D_0\ne1 .
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:fourier}
For $Ny^2>\delta M$ one has
\begin{align}
 \Phi_k(F)(z)={}& A_k(F)y^{1-k}+\tfrac12 L(1-k,\chi_{D_0})c_0(0)
                                                      \notag\\
 &+\sum_{d\ge1}\sum_{n\in\ZZ}\chi_{D_0}(d)d^{k-1}e(dnx)
       \left\{\mathbf1_{n>0}c_{rn}(m_n)e^{-2\pi dny}
                        +\mathcal E_{d,n}(y)\right\}. \label{eq:expansion}
\end{align}
The series of grouped terms converges normally, with all derivatives,
on compact subsets of this region. For $D_0=1$ and $k\ge2$,
\begin{equation}\label{eq:zeroRes}
 A_k(F)=2\ii N\sqrt N\,C_{k,1}\sum_{\mathfrak p}
  \Res_{\mathfrak p}
  \left(F^{(r)},v^{\kappa-2}\overline{\theta_{N,k-2}}\right).
\end{equation}
For $D_0=1$ and $k=1$ the unary pairing in \eqref{eq:zero}
is retained.
\end{theorem}

\begin{proof}
We first give the calculation on the truncated strip. The estimates
justifying the finite parts and the full range of $y$ follow below.
Write the third coordinate of $X$ as $c$ in this proof. In the
lattice $\delta L_N$ with form $q/\delta$, partially Fourier
transform in $a/\delta$ using the sign $e(d a/\delta)$ in the
integral for the conjugated kernel. The rows indexed by $(c,d)$
are permuted, up to the choice of sign of the second index, as
the bottom rows of integral matrices. Indeed the hyperbolic part
of the quadratic form is $-(a/\delta)c$. Translation shears the
Fourier index by $c$ and the Fourier transform for $S$ interchanges
the indices with one sign change. This calculation before the
genus projection is recorded in Appendix~\ref{app:rows}.
The intertwiner commutes with the slash action. The zero row
is modular, and every other orbit has a representative $(0,d)$,
$d>0$, with the two signs contributing equally by parity.

In the row $c=0$ the conditions \eqref{eq:sets} force
\begin{equation}\label{eq:rowclass}
 b=\delta n,\qquad h\equiv rn\pmod{2N},\qquad
                 \chi_{D_0}([0,-\delta n,a])=\chi_{D_0}(a).
\end{equation}
For odd $D_0$ the first assertion follows from $\delta\mid b^2$.
If $D_0=4D_1$ then $D_1$ is square-free and congruent to $2$ or
$3$ modulo $4$. Write $b=2|D_1|t$. The congruence
$D_1t^2\equiv h^2\pmod4$ forces $t$ even. We then have
$r(h-rn)\equiv0\pmod{2N}$ and $h^2\equiv D_0 n^2\pmod{4N}$.
An odd prime common to $r$ and $N$ divides $N$ exactly once and
divides $h$. If $r$ is even then $4\nmid N$, since $D_1$ is
not a square modulo $4$. For odd $N$ the parity of $h$ suffices,
and for $2\parallel N$ its square modulo $8$ determines the
even class modulo $4$. This proves the second assertion at every
prime. The last follows from the definition of the genus character.

Put $s=a-\delta n x$. Poisson summation in $a$ gives the finite
factor
\[
 \frac1\delta\sum_{a_0\bmod\delta}\chi_{D_0}(a_0)e(-da_0/\delta)
       =\frac{\overline{\mathfrak g_{D_0}}}{\delta}\chi_{D_0}(d)
\]
and the phase $e(dnx)$. In particular the zero row vanishes if
$D_0\ne1$. The Gaussian integral in $s$ contributes
\[
 \frac{\sqrt{N\delta}\,y}{\sqrt v}\,
 e^{-\pi N d^2y^2/(\delta v)}
\]
times the $k$-th moment of $(s+\ii\delta n y)/y^2$.
The mean of $s$ after Fourier transformation is
$\ii Ndy^2/v$ and its variance is $N\delta y^2/(2\pi v)$,
in the sense of Gaussian moments. At $d=0$, $D_0=1$, the resulting
moment is precisely $y^{-k}$ times the conjugate polynomial of
\eqref{eq:unary}. This gives \eqref{eq:zero}.

For $d>0$ the two signs remove the factor $2$ from
\eqref{eq:constant}. Since
\[
 F_{rn}(\tau)e(-m_n\bar\tau)
              =F_{rn}(\tau)e(-m_n\tau)e^{-4\pi m_n v},
\]
the strip integral involves the period in \eqref{eq:period}.
Set $v=d^2 w/\delta$. Incorporating the factor
$(2\ii N)^{-k}$ into the moment, the contribution at $(d,n)$ is
\begin{equation}\label{eq:strip}
 \chi_{D_0}(d)d^{k-1}e(dnx)
 \int_0^\infty c_{F_{rn}}(m_n;d^2w/\delta)\,
                         \partial_w I_{k,dn}(w,y)\dd w .
\end{equation}
Indeed the exponential generating function of the normalised
moment, after extracting $d^{k-1}$, is
$\exp(t/2+dnwt/(2Ny)-wt^2/(16\pi Ny^2))$.
The distributional pullback in \eqref{eq:strip} is by a positive
dilation. Lemma~\ref{lem:periods} gives \eqref{eq:endpoint}
and \eqref{eq:complete} gives the first term in braces.
For $n=0$ the constant periods must first be summed with the same
upper cutoff in $v$. Their finite part is
$\tfrac12 L(1-k,\chi_{D_0})c_0(0)$ by
Lemma~\ref{lem:constant}. Finally, differentiating
\eqref{eq:unary} gives
\[
 \theta_{N,k}=\frac N\pi
       \left(2\ii\partial_\tau+\frac{\kappa-2}{v}\right)
                          \theta_{N,k-2}\qquad(k\ge2).
\]
Consequently the density for the pairing in \eqref{eq:zero}
is $-2\ii N/\pi$ times the $\bar\tau$-derivative of the
expression in \eqref{eq:zeroRes}. The top integral has no
constant term. Its nondecaying monomials have half-integral,
nonintegral powers of $v$. Formula \eqref{eq:Stokes} gives
\eqref{eq:zeroRes}.

We now justify unfolding. For positive cutoffs the rows converge
normally on the compact truncated fundamental domain. Unfolding
a nonzero orbit gives the strip up to height $T$ with translated
polar discs and the other cusp translates removed. In a band
$u_0<v<2u_0$, $0<u_0<1$, there are $O(u_0^{-1})$ poles
modulo translations. Indeed fixed small hyperbolic discs on the
quotient lift to discs of fixed area in a slightly wider band.
In the coordinate $(\tau-\mathfrak p)/h_{\mathfrak p}$, modularity
bounds the rescaled principal parts by a power of
$1+h_{\mathfrak p}^{-1}$. In particular, for a fixed input and
any component $A$,
\begin{equation}\label{eq:betaBound}
 |\beta_{\mathfrak p,a}(A,m)|
 \ll (1+h_{\mathfrak p}^{-1}+|m|)^C e^{2\pi m h_{\mathfrak p}} .
\end{equation}
Taylor subtraction in the discs gives the same polynomial loss
for the finite parts against a smooth density, with finitely many
derivatives of that density.

Off the discs, reduction to $\cF$ bounds $F$ for small $v$ by
$v^{-C}\exp(2\pi M/v)$. Before taking a period the Gaussian is
$\exp(-\pi Nd^2y^2/(\delta v)-2\pi m_n v)$. Thus for
$Ny^2>2\delta M$ the small bands, including their polar finite
parts, are bounded by
\[
 (1+u_0^{-1}+d+|n|)^C
       \exp\left(-c(d^2/u_0+n^2 u_0)\right)
\]
with $c>0$ locally uniform. This is summable on dyadic bands.
The omitted cusp translates lie below $1/T$ and give zero in
the limit. Above a fixed height exceeding all poles, horizontal
integration leaves the constant periods. The bound
$|c_{rn}(m_n)|\ll e^{2\pi v_1m_n}$ for a fixed regular $v_1$
above the poles gives exponential decay in $n^2v+d^2/v$ for
$n\ne0$ and $v$ large. For $n=0$ the common cutoff calculation
applies. Thus we may unfold as in \cite[Appendix~A.4]{Ell}
and apply \eqref{eq:period} on successively larger strips.

To reach $Ny^2>\delta M$ it suffices to prove local normal
convergence of the grouped series there. Write $Y=\sqrt{N/\delta}\,y$
temporarily. For large $m=m_n>0$, choose a regular height $v_*$ in
a small relative interval about $Y/\sqrt m$ with
\begin{equation}\label{eq:shift}
 m v_*+M/v_* \le 2(1-2\epsilon)Y\sqrt m ,
 \qquad
 \operatorname{dist}(v_*,\{h_{\mathfrak p}\})\gg v_*^3 .
\end{equation}
The first inequality is possible uniformly on compact sets
because $Y^2>M$. For the second, deleting intervals of radius
$m^{-3/2}$ about the $O(\sqrt m)$ nearby heights removes length
$O(m^{-1})$ from an interval of length comparable to $m^{-1/2}$.
At this height reduction and the local Laurent expansions give
\[
 |c_{F_{rn}}(m;v_*)|\ll
   (1+m)^C\exp\left(2\pi(mv_*+M/v_*)\right).
\]
Replace the cusp coefficient in each brace of \eqref{eq:expansion}
by this period minus the step residues above $v_*$. For a pole
above $v_*$ the integral in its step term now runs, with reversed
sign, from $h_{\mathfrak p}$ to infinity in the original variable
$v$. The growth $e^{2\pi m h_{\mathfrak p}}$ in
\eqref{eq:betaBound} consumes at most half of $e^{-4\pi mv}$
there. The endpoint derivatives satisfy the same estimate.
For the lower poles use $e^{2\pi m h_{\mathfrak p}}\le
e^{2\pi m v_*}$ and the inequality
\[
 \pi d^2Y^2/v+4\pi m v\ge4\pi dY\sqrt m .
\]
Reserving a small fraction of the first exponential for the
dyadic pole count and polynomial factors, \eqref{eq:shift}
bounds the remaining terms by $O(e^{-c d|n|})$. For bounded
$n\ne0$ any fixed regular shift works as $d$ grows. For $n=0$
the polar terms are $O(e^{-c d^2})$ since the heights are bounded
above. All strict bounds persist under differentiation and in
small complex neighbourhoods of $x,y$.

If $Q(z,1)=0$ and $Q=[Nc,-b,a]$ is nonzero, then
$-\delta m=Nc^2y^2$ with $c\ne0$. Thus the lift
is real analytic on the whole stated region. Analytic continuation
from $Ny^2>2\delta M$ proves \eqref{eq:expansion}.
\end{proof}

The Fourier coefficients also have a continuation below the first
CM height. For fixed $j$ write $\widehat\Phi_k(j,y)$ for the coefficient of
$e(jx)$ on the right of \eqref{eq:expansion}. It is real analytic
for all $y>0$, since for $j\ne0$ only finitely many $d$ enter and
for $j=0$ the polar series is Gaussian in $d$. At a height not
containing a contributing CM point,
\begin{equation}\label{eq:crossing}
 \int_0^1 \Phi_k(F)(z)e(-jx)\dd x
  =\widehat\Phi_k(j,y)+2\pi\ii e^{-2\pi j y}
     \sum_{\substack{w\bmod\ZZ\\ \Im w>y}}
       \operatorname*{res}_{z=w}
        \left(e(-jz)\,\Phi_k(F)(z)\right).
\end{equation}
Only \eqref{eq:principal} enters the ordinary residues here.
Indeed in a narrow band around a singular height one can subtract
periodic meromorphic functions with these principal parts, obtained
from the cotangent and its derivatives. The remainder has
real-analytic Fourier coefficients across the band. The rectangle
argument of Lemma~\ref{lem:periods} gives the difference of the
two continuations for the subtracted terms. Iteration gives
\eqref{eq:crossing}. This is a change of the horizontal contour.
The geodesic jumps in \eqref{eq:walls} are jumps of the lift itself.

\section{Recovery of the interior poles}

For fixed $j$ and $h$, Appendix~\ref{app:gaussian} gives
\begin{equation}\label{eq:asymptotic}
 \partial_h^{a-1}I_{k,j}(h,y)\sim
 \frac{\sqrt h}{2^k\pi\sqrt N\,y}
 \left(\frac{\pi Ny^2}{h^2}\right)^{a-1}
 e^{-\pi Ny^2/h-\pi j^2h/N}
 \qquad(y\longrightarrow\infty).
\end{equation}
The exponential distinguishes heights, and its polynomial
prefactor distinguishes orders at a fixed height.

\begin{lemma}\label{lem:negative}
All the negative Fourier modes in \eqref{eq:expansion} vanish
near infinity if and only if
\begin{equation}\label{eq:square}
 \sum_{\substack{\mathfrak p\bmod\ZZ\\ \Im\mathfrak p=h}}
          \beta_{\mathfrak p,a}(F_{rn},m_n)=0
 \quad\text{for all } n\ge1,\ h>0,\ a\ge1 .
\end{equation}
\end{lemma}
\begin{proof}
Use induction on $n$ at frequency $-n$. The terms with $d>1$
involve the sums in \eqref{eq:square} for $n/d$, up to the
constant parity sign. They vanish by induction. For $d=1$ the
remaining expression is a sum of endpoint derivatives at $\delta h$.
If some sum in \eqref{eq:square} is nonzero, take the greatest
such height and then the largest order there. This is possible
because there are only finitely many poles above any positive
height on the cylinder. Its term dominates by
\eqref{eq:asymptotic}. To see this also for the infinite lower
tail, take a smaller height separating the leading term from the
rest. The estimate \eqref{eq:betaBound} and the dyadic count
allow an arbitrarily small fraction of
$e^{-\pi Ny^2/(\delta h)}$ to absorb all powers of $h^{-1}$.
The remaining exponential still decays strictly faster on the
tail. This contradiction proves the induction. Conversely
\eqref{eq:square} kills each negative mode separately.
\end{proof}

For the arithmetic step we need the components $rn$ of modular
translates. We first determine which vectors they detect. In
the next lemma the projective class of a bottom row $(c,d)$
modulo $p$ is the line $[c:d]\in\mathbb P^1(\mathbb F_p)$.

\begin{lemma}\label{lem:localrows}
Let $V\in\CC[\ZZ/2N\ZZ]$ be invariant under the $\sigma_p$,
and let $\rho$ be $\rho_N$ or its dual. At finitely many primes
prescribe nonempty sets of allowed bottom row lines. At odd
$p\mid (N,D_0)$ exclude at most two lines. If $2\mid(N,D_0)$
allow at least two lines at $2$. Suppose that
\[
              (\rho(g)V)_{rn}=0\qquad(n\in\ZZ)
\]
for all $g\in\SL(\ZZ)$ with allowed bottom rows, using either
metaplectic lift. Then $V=0$.

If $2\mid(N,D_0)$ and the only allowed line at $2$ is $[1:d]$,
the conclusion at each fixed odd component is instead
\begin{equation}\label{eq:dyadic}
     V_1=V_3=0,\qquad V_2=\pm V_0 ,
\end{equation}
where the subscripts here refer to the component modulo $4$.
The sign depends only on the allowed line.
\end{lemma}

\begin{proof}
Write $t=2N$, $s=(r,t)$ and $\lambda=1$ for $\rho_N$,
$\lambda=-1$ for its dual. The indices $rn$ run through
$s\ZZ/t\ZZ$. The span of the corresponding basis vectors is
the fixed space of multiplication by $e(\lambda j/s)$ on the
$j$-th coordinate. To compute its inverse image under $\rho(g)$
use the translations and multiplications
\[
 W(a,b)\ve_j=e\left(\frac{\lambda b(2j+a)}{2t}\right)\ve_{j+a}.
\]
By the formulas for $T,S$, conjugation by their Weil matrices
sends $(a,b)$ to $(a,b+a)$ and $(b,-a)$ respectively. Thus
\[
 \rho(g)^{-1}W(0,t/s)\rho(g)=W(-ct/s,dt/s).
\]
By unitarity $V$ is orthogonal to the fixed space on the right.
For every exact prime power $s_p\parallel s$ the $(s/s_p)$-th
power is $W(-ct/s_p,dt/s_p)$. These powers together generate
the same cyclic group. Each acts on the $p$-primary factor
alone, since the shift is zero at the other primes and the
phase depends only on $j\bmod s_p$. Thus the fixed space is the
tensor product of the local fixed spaces, with full factors at
primes outside $s$. Local bottom rows, including their lifts
modulo prime powers, can be chosen independently by the Chinese
remainder theorem and surjectivity of reduction for $\SL(\ZZ)$.
It suffices to span the invariant subspace at each prime.

For odd $p\mid s$ one has $p\parallel t$ and $s_p=p$. The
line $[0:1]$ gives the span of $\ve_0$ locally. For $[1:d]$ the
fixed space is the line of the vector
\[
 \left(e\left(-\frac{\lambda d\,\overline{2t/p}\,j^2}{p}\right)
                         \right)_{j\bmod p},
\]
where the bar denotes the inverse modulo $p$. This follows by
substitution in $W(-t/p,dt/p)$, whose shift generates the local
group. Rescaling the row by a unit takes a generator to a power
prime to $p$ and leaves the line unchanged.

These vectors span the even functions of $j$ after removal
of any two lines. Indeed, push an even function orthogonal to
the remaining vectors forward by $j\mapsto j^2$, adding its
values in each fibre. Its finite Fourier transform is supported
at the missing finite parameters, up to a fixed unit. If at
most one is missing, inversion gives a multiple of a character,
which must vanish since the pushforward is zero on nonsquares.
If two are missing, the line $[0:1]$ is present. The value at
zero is then zero, so inversion gives a multiple of a difference
of two distinct characters. This difference is nonzero at any
nonsquare. Thus the pushforward is zero, and evenness gives the
claim.

Suppose $2\mid s$. Replacing $g$ by
$S T^{tL}S^{-1}g$, where $L$ is odd and divisible by all the
odd primes with prescribed lines, preserves the line conditions.
Since $T^{tL}$ acts by $(-1)^j$, this operation translates the
output indices by $t/2$. When $N$ is odd it therefore tests
both indices modulo $2$. When $N$ is even we have $t\equiv4
\pmod8$. It then suffices to use the two even indices modulo
$4$, even if $4\mid r$ and initially only zero was sampled.

For these two indices the inverse image is the fixed space of
$W(-ct/2,dt/2)$ locally. In the even subspace modulo $4$ take
the orthogonal basis
\[
     \ve_0+\ve_2,\qquad \ve_0-\ve_2,\qquad \ve_1+\ve_3 .
\]
For rows $[0:1]$, $[1:0]$, $[1:1]$ the fixed spaces are spanned
by the first two, the first and third, and the last two vectors,
respectively. This follows immediately from the shift by $-ct/2$
and the sign $(-1)^{d(j-ct/4)}$. Any two rows suffice. If only
$[1:d]$ is available, the orthogonal complement gives
\eqref{eq:dyadic}. This completes the tensor product argument.
\end{proof}

\begin{lemma}\label{lem:separate}
Let $A=A^{\rm inv}$ be a meromorphic modular form of type $\rho_N$
or its dual. Fix $\sigma\in\{1,-1\}$ and assume $\sigma m_n$
is an allowed index for $A_{rn}$. If for every $h>0$ and $n\ge1$,
\begin{equation}\label{eq:leading}
 \sum_{\substack{\mathfrak p\bmod\ZZ\\\Im\mathfrak p=h}}
  [(\tau-\mathfrak p)^{-a}] A_{rn}(\tau)\,
             e(-\sigma m_n\Re\mathfrak p)=0
\end{equation}
at the largest order $a$ of an interior pole, then $A$ has no
interior pole.
\end{lemma}
\begin{proof}
Suppose such poles exist. At a pole $\xi$ of order $a$ write
$V_\xi=[(\tau-\xi)^{-a}]A$. Its translate $V_{g\xi}$ is a
nonzero scalar multiple of $\rho(g)V_\xi$ by modularity.
For fixed $h$ and any sampled component $b$ take $n$ in the
progression $rn\equiv b\pmod{2N}$.

Separate the finitely many real parts at height $h$ into classes
modulo $\QQ$. The sum for each class vanishes on the whole
progression. Indeed, divide by the phase of a representative of
one class. On a further progression fixing the phases within that
class, average over its positive terms. Every other class has a
quadratic phase with irrational leading coefficient and has
average zero by Weyl's theorem. The rational phases are periodic,
so every congruence class of the original progression is covered.
This argument applies to each component.

First suppose that a pole of order $a$ is not CM. Fix such a point
$\xi$ and consider the poles of order $a$ in $\PSL(\QQ)\xi$.
There are only finitely many orbits under $\PSL(\ZZ)$. The
stabiliser of $\xi$ in $\PSL(\QQ)$ is trivial, since the fixed
point equation of a nonidentity element is linear or quadratic
over $\QQ$. Thus each orbit has a well-defined denominator,
the least positive integer $s$ with $s g$ integral for a determinant-one
representative $g$ taking $\xi$ to the pole. Left multiplication
by $\SL(\ZZ)$ preserves it.

Choose an orbit of largest denominator $s$, represented by
$g\xi$. For each prime dividing $s$, require that the bottom row
of $\gamma\in\SL(\ZZ)$ should not annihilate $sg$ modulo that
prime. This excludes at most one line since $sg$ is nonzero
modulo each such prime. The bottom row of $s\gamma g$ is then
primitive, since outside $s$ we have invertible reduction.
If $u/v$ is a reduced nonintegral rational, the denominator of
\[
 \begin{pmatrix}1&u/v\\0&1\end{pmatrix}\gamma g
\]
is exactly $sv$. At each prime dividing $v$, the top row after
multiplication by $sv$ is nonzero modulo that prime. At the other
primes dividing $s$ the bottom row has this property.
Consequently $\gamma g\xi$ has no other pole of order $a$ in
its rational horizontal class modulo $\ZZ$. The separated
equations \eqref{eq:leading} kill every sampled component of
$V_{\gamma g\xi}$. Lemma~\ref{lem:localrows} applied to $V_{g\xi}$
gives a contradiction.

It remains to consider CM poles. Choose a pole of order $a$ whose
primitive positive definite form has discriminant $d_0<0$ of
largest absolute value. Take translates for which the leading
coefficient $A_0$ of the form $[A_0,B_0,C_0]$ is prime to
$2N\delta d_0$. Indeed, under a matrix with bottom row $(c,d)$
the new leading coefficient is the original form evaluated at
$(d,-c)$. At each prescribed prime one therefore excludes at
most two projective lines, by primitivity. At $2$ there is at
least one permitted line, as one sees from the values at
$(1,0),(0,1),(1,1)$.

The height is $\sqrt{|d_0|}/(2A_0)$. Another CM pole of the same
order and height has $|d'| A_0^2=|d_0| (A')^2$. Coprimality gives
$A_0\mid A'$, and maximality gives $A'=A_0$, $d'=d_0$.
The real parts are $-B'/(2A_0)$, where $B'$ has fixed parity
and
\[
 (B')^2\equiv d_0\pmod{4A_0}.
\]
For every prime power $\ell^e\parallel A_0$ there are just the
two possibilities $B'\equiv\pm B_0\pmod{\ell^e}$, since $A_0$
is odd and $B_0$ a unit there. These signs determine the point
modulo translations.

For clarity, divide the phases by the one for $B_0$ and fix a
positive $n_0$ with $rn_0\equiv b\pmod{2N}$. Absorb the phases
at $n_0$ into the coefficients. The remaining characters are
\[
 e\left(\frac{\sigma\delta}{A_0}\,
       \frac{n^2-n_0^2}{4N}\,\frac{B'-B_0}{2}\right).
\]
Independently at each $\ell^e\parallel A_0$, choose $n$ equal
to $0$ or $1$ modulo $\ell^e$, keeping $n\equiv n_0\pmod{2N}$.
The two values of $(n^2-n_0^2)/(4N)$ differ by a unit there.
The two values of $(B'-B_0)/2$ also differ by a unit.
The character matrix over this prime power is therefore
invertible, since the ratio of its cross products is a nontrivial
$\ell^e$-th root of unity. By the Chinese remainder theorem the
full matrix is the tensor product of these matrices. Missing
signs may be assigned coefficient zero. If $A_0=1$ there is just
one point. Thus all sampled coordinates of the leading vector
vanish at all these translates. Lemma~\ref{lem:localrows} proves
the assertion unless $2\mid(N,D_0)$ and only one line is
permitted at $2$.

In this last case $d_0\equiv1\pmod8$. In fact a primitive form
with even middle coefficient has exactly two odd values on the
three lines, and for odd middle coefficient it has just one
precisely when the product of its outer coefficients is even.
For any pole of this discriminant with even leading coefficient,
the permitted line has $c$ odd. Applying the preceding argument
to its translates proves \eqref{eq:dyadic} at the pole itself.

Choose a translate with $A_0=2A_1$ and $(A_1,2N\delta d_0)=1$.
To arrange this at $2$, lift a zero line of the form modulo $2$
to give value $2$ modulo $4$. Its gradient modulo $2$ is nonzero
there since the middle coefficient is odd. As before every
order-$a$ pole at this height has the same $A_0,d_0$, since
$(A_0,d_0)=1$. Write $N=2M'$ with $M'$ odd. Fix $n$ modulo $M'$
and fix its parity. This fixes $rn$ modulo $2N$, since $r$ is
even. Varying $n$ modulo $A_1$ separates all the odd prime
power choices of $B'$ exactly as above. In this calculation
$m_n-m_{n_0}=\delta(n^2-n_0^2)/(8M')$ is an even integer
when $n\equiv n_0\pmod{2M'}$, so the phase modulo $2$ is fixed.

For each remaining pair, the two possible middle coefficients
modulo $4A_1$ differ by $2A_1$. The real parts differ by $1/2$
modulo one. Give an absent point leading vector zero. If
$8\mid\delta$ then $4\mid r$ and the sampled component at $2$
is always zero modulo $4$. On changing the parity of $n$ while
keeping it fixed modulo $M'$, $m_n$ changes by an odd integer.
The relative phase changes sign, so both leading coefficients
at index zero modulo $4$ vanish. Equation \eqref{eq:dyadic}
gives the other coordinates.

If $4\parallel\delta$ then $r\equiv2\pmod4$. Even and odd $n$
sample indices $0$ and $2$ modulo $4$, respectively, with the
same odd component. The change of $m_n$ is an odd multiple of
$1/2$. Hence the ratio of the two relative phases is $\ii$ or
$-\ii$. At each point \eqref{eq:dyadic} relates the two
coordinates by a sign. The two equations are therefore
independent, and both leading coefficients vanish. Varying
$n$ modulo $M'$ handles all sampled odd components. At the odd
ramified primes these components alone need not exhaust the
leading vector, so we make the last translation step explicit.

Keep the chosen pole with $A_0=2A_1$ and allow further translations
by matrices congruent to the identity modulo $4$, requiring the
new leading coefficient to remain prime to the odd part of
$N\delta d_0$. The preceding argument kills every sampled odd
component for each index modulo $4$ at every such translate.
At the odd primes at most two lines are excluded. The odd part
of the proof of Lemma~\ref{lem:localrows}, now with the full
factor at $2$, shows that the leading vector at the chosen pole
is zero. This final contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iv)} for $\Phi_k(F)$]
The kernel symmetries in Section~\ref{sec:theta} allow us to
replace $F,G$ by $F^{\rm inv},G^{\rm inv}$ in every lift,
including \eqref{eq:additive}. For weakly holomorphic $F$,
\eqref{eq:dS} gives holomorphicity off those singularities.
Meromorphicity at the cusps also follows from Borcherds'
Theorem~14.3 applied to the image of $F$ under the intertwiner
in Section~\ref{sec:theta}. Alternatively, in a scaled cusp the
matched tail of the argument in Section~\ref{sec:singularities} has
polynomial growth away from the CM points. For $m\ge0$ use
$Q_z^2/N+4q(X)\ge2(q(X)+Q_z^2/(2N))$, and for the finitely many
negative indices the nonzero lower-left entry forces quadratic
growth of $Q_z^2$ in the cusp height. The compact integral
has polynomial growth by the Gaussian sum. The change of cusp
uses a fixed rational matrix, so the lattice coordinates have
bounded denominators. A periodic holomorphic function of
polynomial growth has a removable singularity at the cusp.

If $\Phi_k(F)$ is meromorphic, its negative Fourier modes near
infinity must be constant multiples of $e^{2\pi |j|y}$. By
\eqref{eq:expansion} each decays, so these multiples vanish.
Lemma~\ref{lem:negative} then gives \eqref{eq:square}.
At the highest pole order this is \eqref{eq:leading} with
$\sigma=1$, after division by $e^{2\pi m_n h}$.
Lemma~\ref{lem:separate} finishes the proof. Applying the result
to a difference of inputs proves the determination assertion.
The argument for the complementary lift is given in
Section~\ref{sec:dual}, and the weight-zero case is proved
in Section~\ref{sec:product}.
\end{proof}

\section{The Shintani lift and cycle integrals}\label{sec:shintani}

Orient $C_Q$ so that $Q_z>0$ lies on its right. Thus $C_Q$
is oriented counterclockwise for $a>0$ and upwards for $a=0$,
$b>0$. Write $c_Q=\Gamma_Q\backslash C_Q$, where $\Gamma_Q$
is the stabiliser of the form $Q$ in $\Gamma$. For $m>0$ let
\begin{equation}\label{eq:trace}
 \tr_{f,D_0}(m,h)=
 \sum_{Q\in\Gamma\backslash\mathcal Q_{4N\delta m,N,-\varepsilon rh}}
 \chi_{D_0}(Q)\FP\int_{c_Q} f(z)Q(z,1)^{k-1}\dd z .
\end{equation}
At a pole on the geodesic $\FP$ is the mean of the two
detours round the disc. Appendix~\ref{app:local} shows that
this agrees with the finite part of the integral along the
punctured geodesic. At a cusp the integral converges since
$f$ vanishes there. For $m\le0$ set the trace equal to zero.

For fixed $m>0$ the sum is finite by reduction of integral
binary quadratic forms and the finite index of $\Gamma$. For square discriminant one can send a rational endpoint
to infinity and reduce the constant coefficient modulo the
linear coefficient. At a nonsquare discriminant the stabiliser
acts by translations of a closed geodesic. In \eqref{eq:trace}
we keep the stabiliser of $Q$ even if the unoriented
geodesic has a larger stabiliser.

For $Q\ne0$ put
\[
 \phi_Q(z,v)=\frac{\sqrt{N\delta}}4 Q(z,1)^{k-1}
   \left(\sgn Q_z-\erf\left(\sqrt{\frac{\pi v}{N\delta}}\,Q_z\right)\right),
 \qquad
 \erf(t)=\frac2{\sqrt\pi}\int_0^t e^{-s^2}\dd s .
\]
At a pole $w$ we evaluate derivatives of $\phi_Q$ by holding
the sign fixed at $\sgn Q_w$, including $\sgn 0=0$. For $N=1$
the function $\phi_Q(z,4v)$ agrees with \cite[(1.4)]{ABS}.

\begin{theorem}\label{thm:shintani}
Write $(\ISh(f))_h=\sum_m b_h(m;v)e(m\tau)$. Then
\begin{equation}\label{eq:shcoeff}
 b_h(m;v)=\tr_{f,D_0}(m,h)
       +\frac{4\pi\ii}{\sqrt{N\delta}}\sum_{w\bmod\Gamma}\Res_{\Gamma,w}
         \left(f,\sum_{Q\ne0}\chi_{D_0}(Q)\phi_Q(\cdot,v)\right).
\end{equation}
The inner sum is taken as in \eqref{eq:sets}.
For every $m$ we have
$\FP_v b_h(m;v)=\tr_{f,D_0}(m,h)$.
\end{theorem}

\begin{proof}
For the coefficient of $e(m\tau)$ consider a nonzero form $Q$
as in \eqref{eq:sets}. When $m\le0$ the sign of $Q_z$ is
constant. Off the geodesic for $m>0$, and everywhere for
$m\le0$, the identity $\partial_{\bar z}Q_z=-\ii Q(z,1)/(2y^2)$ gives
\[
 \partial_{\bar z}\phi_Q(z,v)=
    \frac{\ii\sqrt v}{4y^2} Q(z,1)^k e^{-\pi v Q_z^2/(N\delta)} .
\]
Thus the desired integral is $-2/\sqrt{N\delta}$ times the
boundary integral of $f(z)\phi_Q(z,v)\,dz$ summed with the
characters. The sum and its derivatives off the cuts converge
normally on compact sets. Indeed $\erfc(t)=1-\erf(t)\le e^{-t^2}$
for $t\ge0$, and $2Q_z^2=|Q(z,1)|^2/y^2+Q_z^2-4N\delta m$.
The first two terms on the right give a positive definite form
in the three coefficients of $Q$. Only finitely many geodesics
of this discriminant meet a given compact set. In a cusp the same
majorant gives polynomial growth, sufficient for removing the
truncation.

On the two sides of a cut the difference of $\phi_Q$ is
$\sqrt{N\delta}\,Q(z,1)^{k-1}/2$. The boundary orientation and the factor
$-2/\sqrt{N\delta}$
give precisely \eqref{eq:trace}. Off the cut the clockwise circle
gives $-2\pi\ii$ times the residue of $f\phi_Q$, hence the
factor $4\pi\ii/\sqrt{N\delta}$ in \eqref{eq:shcoeff}.
If a pole is on a cut, the sign part of the integral consists of
the two straight portions and the two semicircles. With their
boundary orientations these are the two detours, each with
coefficient $1/2$. Only the smooth error function contributes
a separate circular residue. One may see this on the covering
disc, where each geodesic through the centre is a diameter,
and divide by the stabiliser order after summing the incident
forms. This proves \eqref{eq:shcoeff} also at intersections.
It gives the vector-valued version of the contour calculation
in \cite[Theorem~1.6]{ABS}.

At a fixed pole $w$ only finitely many forms of the given discriminant
have bounded $|Q_w|$. Those with $Q_w\ne0$ contribute
exponentially small terms, including all the required derivatives.
If $Q_w=0$, the Taylor expansion of the error function gives
only positive half-integral powers of $v$ after the residue.
They have zero constant term. This proves the last assertion.
\end{proof}

There is an equivalent expansion in the elliptic coefficients of
$f$. For the raising operator in the introduction write $R_j^n=R_{j+2n-2}\cdots R_j$, with $R_j^0$ the identity.
Following \cite[\S1.3]{ABS}, put
\[
 \theta^*_{1-k,h}(z,\tau)=
   \sum_m\sum_{Q\ne0}\chi_{D_0}(Q)\phi_Q(z,v)e(m\tau),
\]
where only the zero form is omitted. The raising operators on
this series act termwise with the sign convention at $w$ given
above. The series and all these evaluated derivatives converge
absolutely. Indeed, after multiplication by $|e(m\tau)|$, the
error function tail and its derivatives are bounded by a
polynomial times the Gaussian of \eqref{eq:Theta}.

\begin{corollary}
The $h$-th component of the Shintani lift is
\begin{align}
 \ISh(f,\tau)_h
 ={}&\sum_{m>0}\tr_{f,D_0}(m,h)e(m\tau) \notag\\
 &+\frac{2(-4)^{1-k}\pi}{\sqrt{N\delta}}
 \sum_{w\bmod\Gamma}\frac1{\omega_w}
 \sum_{a\ge1}\frac{c_{f,w}(-a)(\Im w)^{a-2k}}{(a-1)!}
 \left.R_{2-2k,z}^{a-1}\theta^*_{1-k,h}(z,\tau)\right|_{z=w}.
 \label{eq:ellSh}
\end{align}
\end{corollary}
\begin{proof}
For a smooth factor $U$ of weight $2-2k$ the residue
\eqref{eq:res} has the form
\begin{equation}\label{eq:ellRes}
 \Res_{\Gamma,w}(f,U)=\frac{(2\ii)^{1-2k}}{\omega_w}
 \sum_{a\ge1}\frac{c_{f,w}(-a)(\Im w)^{a-2k}}{(a-1)!}
                          (R_{2-2k}^{a-1}U)(w).
\end{equation}
Indeed for $t=X_w(z)$, the pure holomorphic Taylor coefficient
of degree $n$ in $(1-t)^{-j}U((w-\bar w t)/(1-t))$ equals
$(\Im w)^nR_j^n U(w)/n!$. This follows by differentiating once,
using $dz/dt=2\ii\Im w/(1-t)^2$ and $y=\Im w/(1-t)$ in the
terms of antiholomorphic degree zero, and then iterating.
Insert $j=2-2k$ and take the residue of $fU\,dz$ to obtain
\eqref{eq:ellRes}. For a term on a cut we apply this calculation
to the mean of the two continuations. Substitution into
\eqref{eq:shcoeff} gives \eqref{eq:ellSh}. The trace series
converges locally normally by subtraction from the Fourier
series of the real-analytic lift and the preceding Gaussian bound.
\end{proof}

At $N=1$, the substitution \eqref{eq:scalarSh} changes the two
multipliers in \eqref{eq:ellSh} to $\sqrt\delta/2$ and
$(-4)^{1-k}\pi$, respectively, as in \cite[Theorem~1.6]{ABS}.

A simple pole on a cycle contributes through the averaged
path alone for that cycle. For a double pole $w\in C_Q$,
differentiating the smooth part of $\phi_Q$ uses
$\partial_z Q_z=\ii\overline{Q(z,1)}/(2y^2)$. The additional
term in \eqref{eq:shcoeff} for this $Q$ is therefore
\begin{equation}\label{eq:incident}
 \frac{\pi\sqrt v\,\chi_{D_0}(Q)}{\omega_w\sqrt{N\delta}}\,
 (2\ii\Im w)^{2-2k}c_{f,w}(-2)
           \frac{Q(w,1)^{k-1}\overline{Q(w,1)}}{(\Im w)^2}.
\end{equation}
For $k\ge2$ the final quotient equals $D\,Q(w,1)^{k-2}$ by
\eqref{eq:pP}. This term disappears on taking the constant
term in $v$.

\section{Regularised adjunction}\label{sec:adjunction}

Away from common singularities, interchanging the two integrals
in the pairing of \eqref{eq:lifts} with $f$ gives \eqref{eq:shintani}. The
only possible failure of this interchange occurs at $v=\infty$
and $Q(z,1)=0$ together. In the first pairing in \eqref{eq:adj}
we take $\FP_T$ for the lift before $\FP_\eta$ in $z$.
In the second we take $\FP_\eta$ at fixed $T$ and then $\FP_T$.

Take the Petersson pairing to be linear in its first entry.
For $t=X_w(z)$, let $s_{w,m}$ be the coefficient of
$(z-\bar w)^{-2k}t^{-k}$ in the contribution of index $m<0$
to \eqref{eq:principal}. The corresponding coefficient of $f$
is $c_{f,w}(-k)$. Write $H_n=\sum_{j=1}^n1/j$, with $H_0=0$.

\begin{theorem}\label{thm:adjoint}
With discs $|X_w|<\eta$ at the interior poles and the height
cutoff $v<T$ at infinity,
\begin{align}
 &\FP(\Phi_k(F),f)_{2k}
       -C_{k,D_0}\sqrt{N\delta}\,\FP(F,\ISh(f))_\kappa
                                                        \notag\\
 &\quad=4\pi(-1)^{k-1}\binom{2k-2}{k-1}
       \sum_{w\bmod\Gamma}\sum_{m<0}
       \frac{1}{(4\Im w)^{2k}\omega_w}\,
       s_{w,m}\overline{c_{f,w}(-k)}
                                                        \label{eq:adj}\\
 &\hspace{40mm}{}\cdot
 \left(2H_{2k-2}-H_{k-1}-\gamma-\log(16\pi|m|)\right).
                                                        \notag
\end{align}
Here $\gamma$ is Euler's constant. The sum is finite. In particular
the two pairings agree up to the indicated normalisation if $f$
is regular at the CM points of \eqref{eq:principal}.
\end{theorem}

The index $m$ has to be retained even when several indices give
the same CM point. Two opposite principal parts can cancel there
while the logarithms in \eqref{eq:adj} remain.

\begin{lemma}\label{lem:localCT}
For $A>0$, $0<R<1$, write $Q_k(t)=\Gamma(k,t)/\Gamma(k)$
for the normalised upper incomplete gamma function. Then
\begin{align*}
 &\FP_T\FP_\eta
   \int_\eta^R s^{1-2k}(1-s^2)^{2k-2}
             Q_k\left(\frac{ATs^2}{(1-s^2)^2}\right)\dd s\\
 &\qquad=\frac{(-1)^{k-1}}2\binom{2k-2}{k-1}
       \left(2H_{2k-2}-H_{k-1}-\gamma-\log A\right).
\end{align*}
Taking $T$ to infinity first at fixed $\eta$ gives zero.
\end{lemma}

We prove this lemma in Appendix~\ref{app:local}.

\begin{proof}[Proof of Theorem~\ref{thm:adjoint}]
Write $\Phi_{k,T}(F)$ for \eqref{eq:lifts} truncated at $v=T$, with
the interior finite parts already taken. For fixed $T$,
\begin{equation}\label{eq:finiteAdj}
 \FP(\Phi_{k,T}(F),f)_{2k}
   = C_{k,D_0}\sqrt{N\delta}
     \FP\int_{\cF_T} F\cdot\overline{\ISh(f)}\,v^\kappa\dd\mu_\tau .
\end{equation}
At finite $T$ the poles in $\tau$ and $z$ are in different
variables. Applying \cite[Lemma~A.1]{Ell} in one variable
bounds its principal value by finitely many derivatives of the
kernel. Applying the same estimate in the other variable
makes the two limits independent. At the $z$-cusps the decay
of $f$ gives an integrable bound for these derivatives.
Taking $\FP_T$ on the right gives the second pairing in
\eqref{eq:adj}.

The difference $\Phi_k(F)-\Phi_{k,T}(F)$ is the tail computed in
Section~\ref{sec:singularities}. On a compact set away from the
contributing roots it and its derivatives tend to zero
exponentially. In a scaled $z$-cusp the terms with $m\ge0$ are
bounded after integration by a polynomial in the height,
uniformly for $T$ large. Indeed the rate is bounded below by
a multiple of the positive definite majorant. Integrating from
a sufficiently large fixed height in $v$ bounds the tail by a
Gaussian sum times inverse powers of this majorant on nonzero
vectors. Both the norm of its inverse matrix and the resulting
sum grow at most polynomially. For $m<0$ the nonzero
lower-left coordinate gives the same bound high in the cusp,
as in the proof of Theorem~\ref{thm:main}. Dominated convergence
against $f$ therefore removes the $z$-cusps.

Fix a root $w$ and write $h=\Im w$, $t=X_w(z)$.
For $Q=[a,b,c]$ with $Q(w,1)=0$ one has
\[
 Q(z,1)=-4a h^2\frac{t}{(1-t)^2},\qquad
 \frac{\pi |Q(z,1)|^2}{N\delta y^2}
       =16\pi |m|\frac{|t|^2}{(1-|t|^2)^2}.
\]
The tail at index $m<0$ is consequently
\[
 s_{w,m}(z-\bar w)^{-2k}t^{-k}
             Q_k\left(\frac{16\pi |m|T|t|^2}{(1-|t|^2)^2}\right).
\]
Since $z-\bar w=2\ii h/(1-t)$ and $y=h(1-|t|^2)/|1-t|^2$,
the product $y^{2k}|z-\bar w|^{-4k}$ equals
$(1-|t|^2)^{2k}/(4h)^{2k}$. Angular integration against
$\bar f$ retains exactly $\overline{c_{f,w}(-k)}$. The remaining
integral is the one in Lemma~\ref{lem:localCT}, multiplied by
$8\pi s_{w,m}\overline{c_{f,w}(-k)}/((4h)^{2k}\omega_w)$.
Summing and applying \eqref{eq:finiteAdj} gives \eqref{eq:adj}.
\end{proof}

\section{Complementary weights and the trace identity}\label{sec:dual}

The kernel \eqref{eq:Thetastar} occurs both in
\eqref{eq:dSh} and in the lift of weight $3/2-k$.
For weakly holomorphic inputs this construction is related to the
local theta lifts of Bringmann, Kane and Viazovska~\cite{BKV}
and to the cycle integrals in \cite{ABS}. The discontinuities
can be separated from the contributions of the interior poles
already in the Fourier expansion.

For $d\ge1$ and $n\in\ZZ$ put
\begin{equation}\label{eq:J}
 J_{d,n}(h,y)=\frac{\ii\delta}{\pi d}
 \left.\partial_t^{k-1}\right|_{t=0}
 \frac{\exp\left(-\ii\delta n y t-
    \frac{\pi Nd^2y^2}{\delta h}
                (1-\frac{\ii\delta t}{2\pi d})^2\right)}
      {1-\frac{\ii\delta t}{2\pi d}} .
\end{equation}
At $h=\infty$ we omit the term in $1/h$. Define the polar
contribution
\begin{equation}\label{eq:dualE}
 \mathcal E^*_{d,n}(y)=
 2\pi\ii\sum_{\mathfrak p\bmod\ZZ}\sum_{a\ge1}
 \frac{(-\ii/2)^{a-1}}{(a-1)!}\,
  \beta_{\mathfrak p,a}(G_{rn},-m_n)
  \left.\partial_h^{a-1}J_{d,n}(h,y)\right|_{h=h_{\mathfrak p}} .
\end{equation}

\begin{proposition}\label{prop:dual}
For $Ny^2>\delta M_G$ the complementary lift is
\begin{align}
 \Phi^*_{1-k}(G)(z)={}&
 \mathbf1_{D_0=1,\ k\ge2}\frac{(k-1)Ny^k}{2\pi}
        \FP\int_{\cF}G^{(r)}\cdot\theta_{N,k-2}\dd\mu_\tau
                                                       \notag\\
 &+\frac{2\overline{\mathfrak g_{D_0}}}{\delta}
 \sum_{d\ge1}\sum_{n\in\ZZ}\chi_{D_0}(d)e(dnx)
 \left\{ c_{G,rn}(-m_n)J_{d,n}(\infty,y)
                       +\mathcal E^*_{d,n}(y)\right\}.
                                                  \label{eq:dualFourier}
\end{align}
A term with zero indicator is omitted. The polar series converges
normally with all derivatives for $y>0$ and is $O(e^{-c y^2})$
as $y\to\infty$, with the same bound for each fixed derivative
after decreasing $c$. The remaining terms give a polynomial in
$x,y$ on each open vertical strip cut out by the walls. At a wall
the Fourier series has the mean value.
\end{proposition}
\begin{proof}
Use the same Poisson sign as in the proof of
Theorem~\ref{thm:fourier}, now for the kernel itself.
In the row \eqref{eq:rowclass}, write $s=a-\delta n x$ as before.
The moment to integrate is $s(s-\ii\delta n y)^{k-1}$. Its
generating function after the Gaussian transformation is
\[
 \frac{\ii Ndy^2+N\delta y^2 t/(2\pi)}{v}
 \exp\left(-\ii\delta n y t+\frac{\ii Nd y^2t}{v}
                  +\frac{N\delta y^2t^2}{4\pi v}\right).
\]
The measure left over, including the factor from $Q_z/\sqrt{N\delta}$,
is $dv/v$ times $\overline{\mathfrak g_{D_0}}\chi_{D_0}(d)/\delta$.
At $d=0$ the finite Fourier transform vanishes unless $D_0=1$.
In that case the factor $t$ selects $(k-1)$ times the polynomial
in \eqref{eq:unary} of degree $k-2$, giving the first line of
\eqref{eq:dualFourier}. At $d>0$ multiply by
$\exp(-\pi Nd^2y^2/(\delta v))$. The primitive from $0$ to $h$
follows from $\int_0^h e^{-A/v}dv/v^2=e^{-A/h}/A$,
and is exactly \eqref{eq:J}. The horizontal factor is now
$G_{rn}e(m_n\tau)$. Lemma~\ref{lem:periods} yields the second
line of \eqref{eq:dualFourier}.

For $Ny^2>2\delta M_G$ the small-band estimate in the proof of
Theorem~\ref{thm:fourier} applies with $M_G$. At the upper end
the constant periods occur for only finitely many $n$.
To pass to the limit first at a fixed frequency $j\ne0$ there
are only finitely many divisors $d$. At $j=0$, $J_{d,0}(T,y)$
is bounded by a constant times $d^{-k}$, since each derivative
produces a factor $d^{-1}$ times a polynomial in $d^2y^2/T$
against a Gaussian. If $k=1$, either $c_{G,0}(0)=0$ by parity
or $\chi_{D_0}$ is nontrivial, and partial summation gives the
limit of the Gaussian cutoff of $\sum_d\chi_{D_0}(d)/d$.
On the original domain the truncated tails are uniformly bounded
on a fixed compact horizontal segment. For a wall term this
follows from the bounded error function in the proof of
Section~\ref{sec:singularities}. Thus these limits are the Fourier
coefficients of the averaged lift.

For \eqref{eq:dualE} the estimate \eqref{eq:betaBound} supplies
$e^{-2\pi m_n h_{\mathfrak p}}$. Together with
$e^{-\pi Nd^2 y^2/(\delta h_{\mathfrak p})}$ this absorbs the
dyadic count and all polynomial factors, giving normal convergence
and the asserted decay. The complete terms have only finitely
many nonzero $n$. For $n>0$ combine $n$ and $-n$ by parity.
Expansion of \eqref{eq:J} gives linear combinations of
\[
 (ny)^a\sum_{d\ne0}\frac{\chi_{D_0}(d)e(dnx)}{d^{k-a}},
                    \qquad 0\le a\le k-1 .
\]
Expanding the periodic character by finite Fourier inversion
reduces these to the Bernoulli series
$\sum_{d\ne0}e(dt)/d^j=-(2\pi\ii)^j B_j(\{t\})/j!$ for
$j\ge1$, using the midpoint at integers when $j=1$.
The break points are on the vertical lines of \eqref{eq:walls}
for lower-left entry zero. The polynomial terms from coincident
lines are added with their signs.

For $Q=[Nc,-b,a]$ with $c\ne0$ the highest point of $C_Q$
satisfies $Ny^2=\delta m/c^2\le\delta M_G$ if the wall contributes.
Analytic continuation on each intervening strip therefore extends
the equality to $Ny^2>\delta M_G$, and averaging gives the
boundary values.
\end{proof}

For weakly holomorphic $G$, \eqref{eq:dstar} makes these
polynomials holomorphic in $z$. They have degree at most $k$
for $k\ge2$, and for $k=1$ the strip polynomials are independent
of $y$, hence constant. In particular the degree is at most
$2k-2$. Across the other walls we add the signed jumps of
\eqref{eq:walls}, so the same bound holds in every chamber.
Only finitely many walls meet a compact path between two
chambers.

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iv)} for $\Phi^*_{1-k}(G)$]
Replace $G$ by $G^{\rm inv}$, which has the same lift. Suppose
$\Phi^*_{1-k}(G)$ is holomorphic in every chamber. On an open
strip high in the cusp, the $\bar z$-derivative of the polynomial
in \eqref{eq:dualFourier} is exponentially small as $y$ tends to
infinity. At each fixed $x$ in this strip it is a polynomial in
$y$, hence zero. Thus the polar series is holomorphic throughout
the high cusp by real analyticity. Its Gaussian decay forces every
Fourier coefficient to vanish, since the coefficients of a
periodic holomorphic function are constant multiples of
$e^{-2\pi j y}$.

For fixed $d,n,h$ the leading term of
$\partial_h^{a-1}J_{d,n}(h,y)$ as $y\to\infty$ is
\[
 \frac{\ii\delta}{\pi d}
 \left(\frac{\ii Nd y^2}{h}\right)^{k-1}
 \left(\frac{\pi Nd^2 y^2}{\delta h^2}\right)^{a-1}
 e^{-\pi Nd^2 y^2/(\delta h)} .
\]
It follows by taking every $t$-derivative on the linear term of
the Gaussian exponent in \eqref{eq:J}. At frequency $n>0$ the
divisor induction and height argument of Lemma~\ref{lem:negative}
now give \eqref{eq:square} with $F_{rn},m_n$ replaced by
$G_{rn},-m_n$. At maximal order apply Lemma~\ref{lem:separate}
with $\sigma=-1$. The converse follows from \eqref{eq:dstar}.
\end{proof}

We now pair $G$ with the Shintani lift. In $\ISh(f)$ the
coefficient of $e(m\tau)\ve_b$ has constant term $\tr_{f,D_0}(m,b)$ in $v$
by Theorem~\ref{thm:shintani}. Its pairing with the principal
part of $G$ gives the left side of the following identity.

\begin{theorem}\label{thm:reciprocity}
The cycle integrals satisfy
\begin{align}
 \sum_b\sum_{m>0}c_{G,b}(-m)\tr_{f,D_0}(m,b)
 ={}&-2\pi\ii\sum_{\mathfrak p}\Res_{\mathfrak p}(G,\ISh(f))\notag\\
    &-\pi\ii\sum_w\Res_{\Gamma,w}^{\rm av}(f,\Phi^*_{1-k}(G)).
                                                    \label{eq:reciprocity}
\end{align}
The sums on the right run over the poles of $G$ and of $f$ on
their respective quotients. At a pole on a wall,
$\Res^{\rm av}_{\Gamma,w}(f,U)$ uses the mean of the two analytic
continuations of $U$ and their derivatives. At an intersection
we take this mean separately for each incident wall.
\end{theorem}

\begin{proof}
Apply \eqref{eq:Stokes} to the weight-two differential
$(G\cdot\ISh(f))d\tau$. Its top term is
\[
 \frac{\ii}{2}\sum_h\sum_{m>0}c_{G,h}(-m)\tr_{f,D_0}(m,h)
\]
by Theorem~\ref{thm:shintani}. For the infinitely many positive
indices of $G$ matched with negative indices of $\ISh(f)$, use
$Q_w^2\ge4N\delta |m|$ when $m<0$. The Gaussian in
\eqref{eq:shcoeff} then absorbs the exponential growth of the
coefficients of $G$ for large $v$. The index zero has zero
constant term.

On the punctured domain the derivative falls on $\ISh(f)$.
By \eqref{eq:dSh} its integral is
$\pi/2$ times the sum of residues of $f$ against the truncated
lift \eqref{eq:star}, followed by the finite part in $T$.
At finite $T$ the derivatives in the residues commute with the
integral by the local Taylor expansions. Off the walls they
also commute with the limit. At a wall through $w$ the upper
endpoint of the matched term gives
\[
 Q(z,1)^{k-1}\erf\left(\sqrt{\frac{\pi T}{N\delta}}\,Q_z\right).
\]
At $z=w$ each derivative has zero constant term in $T$. Indeed
the value is zero and the Taylor coefficients of positive order
involve only powers $T^{j+1/2}$, $j\ge0$. This is exactly the
mean of the two analytic continuations of
$Q(z,1)^{k-1}\sgn Q_z$, including their derivatives.
At an intersection one averages the sign of each incident form
in this manner. Thus the integral of the derivative is
$\pi/2$ times $\sum_w\Res^{\rm av}_{\Gamma,w}(f,\Phi^*_{1-k}(G))$.
Substitution into \eqref{eq:Stokes} proves \eqref{eq:reciprocity}.
\end{proof}

\section{Hecke operators}

Let $p\nmid2ND_0$ be prime. In integral weight $j$ use
\[
 T_p f(z)=p^{j-1}f(pz)+\frac1p\sum_{a\bmod p}f((z+a)/p).
\]
On half-integral weight we use the operator $T(p^2)$ of
Bruinier and Stein~\cite[Theorem~4.10]{BS}. For an expansion
$\sum_{h,m}a_h(m;v)e(m\tau)\ve_h$ of weight $\kappa$ and
type $\rho_N^\varepsilon$ its coefficient at $(h,m)$ becomes
\begin{align}
 &a_{ph}(p^2m;v/p^2)
    +p^{k-1}\left(\frac{\varepsilon 4Nm}{p}\right)a_h(m;v)
    +p^{2k-1}a_{h/p}(m/p^2;p^2v).
                                                        \label{eq:Tp}
\end{align}
Here $h/p$ denotes the unique class whose product with $p$ is
$h$. The last term is zero for an inadmissible index. For $G$
replace $(k,\varepsilon)$ by $(1-k,-\varepsilon)$, and for
$\Theta_k^*$ replace $k$ by $k-2$. The symbol
follows from the signature $\varepsilon$ and the cyclic
quadratic form by quadratic reciprocity. The positive dilations
of $v$ follow from the three upper triangular coset types.
The calculation applies also to the distributional periods of
Lemma~\ref{lem:periods}, since the substitutions are affine with
positive real slope. In particular it transports every derivative
of a point mass.

\begin{theorem}\label{thm:hecke}
For the inputs $F,G,f$ of the introduction,
\begin{align*}
 \Phi_k(T(p^2)F)&=T_p(\Phi_k(F)),&
 \Phi^*_{1-k}(T(p^2)G)&=T_p(\Phi^*_{1-k}(G)),\\
 \ISh(T_p f)&=T(p^2)(\ISh(f)).
\end{align*}
\end{theorem}

\begin{proof}
We first prove the kernel identity
\begin{equation}\label{eq:heckeKernel}
 T_p^{(z)}\overline{\Theta_k}
       =\overline{T(p^2)^{(\tau)}\Theta_k}.
\end{equation}
For a determinant-$p$ representative $g$ of the Hecke
correspondence, let $Y=g^{-1}Xg$. Under the determinant-normalised
weight $2k$ slash in $z$, the summand for $X$ becomes the
summand for $Y$ with its original character $\chi_{D_0}(Q_X)$.
Indeed $Q_X(gz,1)=p(cz+d)^{-2}Q_Y(z,1)$ and $(Q_X)_{gz}=(Q_Y)_z$.
Each representative carries the factor $p^{k-1}$.

Away from $p$ the upper triangular representatives preserve the
lattice and the component congruences. They multiply the genus
character by $\chi_{D_0}(p)$. To see the latter, write
$g=\mat{\alpha}{\beta}{0}{\lambda}$ with $\alpha\lambda=p$.
For the factorisation $N=N_1N_2$, the form $[N_1a,b,N_2d]$
of $X$ is the corresponding form of $Y$ evaluated at
$(\alpha U,N_1\beta U+\lambda V)$ and divided by $p$.
The change is invertible modulo $|D_0|$. This calculation also
defines the character for matrices with denominators powers of
$p$ by reducing those denominators modulo $|D_0|$.

At $p$ the lattice is the trace-zero integral matrices. The
multiplicity of $Y$ counts index-$p$ sublattices of $\ZZ_p^2$
preserved by $Y$, since the lattices $p g^{-1}\ZZ_p^2$ are
exactly those sublattices. Necessarily $pY$ is integral and
$q(Y)$ is $p$-integral. If $Y$ is integral and nonzero modulo
$p$, the invariant lines are the eigenlines, numbering
$1+(\frac{4Nq(Y)}p)$, by the characteristic polynomial. If
$Y$ is zero modulo $p$, the number is $p+1$. For nonintegral
$Y$ the only possible lattice is
$\{u\in\ZZ_p^2\mid Yu\in\ZZ_p^2\}$. It has index $p$ since
$pY$ has rank one modulo $p$, and is stable since
$Y^2=(q(Y)/N)I$.

On the other side of \eqref{eq:heckeKernel} substitute $X=pY$
in the first term of \eqref{eq:Tp} and $X=Y/p$ in the last.
The factors $\sqrt v$ and $Q_X(z,1)^k$ give, after removal of the
common factor $\chi_{D_0}(p)p^{k-1}$, the multiplicities $1$ on
the first set and $p$ on $Y\in pL_N'$ at $p$. The middle term
gives $(\frac{4Nq(Y)}p)$ on integral $Y$, since
$\varepsilon\delta=D_0$. Their sum is exactly the preceding
count. This proves \eqref{eq:heckeKernel}.

For the Millson kernel the count is unchanged. The polynomial
has total degree $k$, but $v^{3/2}$ gives $p^{-3}$ under
$v\mapsto v/p^2$. Thus the common factor on the $\tau$ side
is now $\chi_{D_0}(p)p^{k-3}$, and the slash in weight $2-2k$
on the $z$ side has multiplier $p^{-k}$. Consequently
\begin{equation}\label{eq:heckeStar}
 T_p^{(z)}\Theta_k^*=p^{3-2k}T(p^2)^{(\tau)}\Theta_k^* .
\end{equation}
In the bilinear integral \eqref{eq:star} the two weights are
opposite. The determinant-normalised slashes pass between its
two factors by inversion. The multiplier outside the coset sum
for $T(p^2)$ in weight $w$ is $p^{w-2}$. Passing from
$w=k-3/2$ to $-w$ therefore contributes $p^{2k-3}$, cancelling
the factor in \eqref{eq:heckeStar}.

In $z$ the two projections of the Hecke correspondence are
interchanged by the inverse double coset. Changing variables
preserves the circular holes, and cusp decay of $f$ removes the
top edges. Moving $T_p$ in the pairing with $f$ and using
\eqref{eq:heckeKernel} proves the statement for $\ISh$.
In $\tau$ use the self-adjoint double coset of
\cite[\S4]{BS} with the same change of variables. To justify
this for $F,G$, work off the CM points and walls of all the
finitely many transformed terms. On the common covering the cusp cutoffs of
the two projections differ by constant height factors in scaled
coordinates. Over a full period of each cusp the matched tails
decay exponentially, by the argument of
Section~\ref{sec:singularities} applied after the upper triangular
changes of variable. Hence their difference tends to zero.
At the finite poles the two projections preserve the hyperbolic
radii. This proves both integral-weight identities on the
complement. The local expansions give equality of singular
parts and of averaged wall values.
\end{proof}

\section{The forms \texorpdfstring{$f_{k,Q}$ and $f_{k,D}$}{f(k,Q) and f(k,D)}}

For $D<0$ let $\mathcal Q_D^+$ consist of the positive definite
forms in $\mathcal Q_D$, including imprimitive forms. In the class normalisation of
Bringmann and Kane~\cite[\S1]{BK} set
\begin{equation}\label{eq:class}
 f_{k,Q}(z)=|D|^{k/2}\sum_{R\in[Q]} R(z,1)^{-k},\qquad
 f_{k,D}=\sum_{[Q]\in\SL(\ZZ)\backslash\mathcal Q_D^+}f_{k,Q}
                    \qquad(k\ge2).
\end{equation}
Here $[Q]$ is the orbit as a set. Thus $f_{k,Q}$ is
$f_{k,D,[Q]}$ in \cite{BK}. The convention for $f_{k,D}$ in
\eqref{eq:class} counts only positive definite forms. Summing
the normalised class forms over both signs, as in \cite{BK},
gives $(1+(-1)^k)f_{k,D}$. In the notation of \cite[(1.1)]{ABS}
the form attached to $\mathcal A=[Q]$ is
$f_{k,\mathcal A}=\sqrt{|D|}\,f_{k,Q}/\pi$.
For $D>0$ we use Zagier's sum
$f_{k,D}=\sum_{Q\in\mathcal Q_D}Q(z,1)^{-k}$ over both signs,
as in \cite[(1.1)]{BK}. The two signs cancel in this last sum
when $k$ is odd.

\subsection{Elliptic and parabolic Poincar\'e series}

For $Q=[a,b,c]\in\mathcal Q_D^+$ write
$w=z_Q=(-b+\ii\sqrt{|D|})/(2a)$ and $h=\Im w$.
At level $N$ let $f_{k,Q}^{(N)}$ be the first sum in
\eqref{eq:class} with $[Q]$ replaced by the single
$\Gamma_0(N)$-orbit of $Q$. Thus $f_{k,Q}^{(1)}=f_{k,Q}$.
We allow any positive definite $Q$. The elliptic series
\eqref{eq:ellP} on $\Gamma$ gives
\begin{equation}\label{eq:classP}
 f_{k,Q}^{(N)}=\frac{(2h)^k}{2\omega_w}\Psi^{w}_{2k,-k},\qquad
 c_{f_{k,Q}^{(N)},w}(-k)=(2h)^k.
\end{equation}
Indeed, $Q(z,1)=a(z-w)(z-\bar w)$ and in $t=X_w(z)$ this is
$-2h\sqrt{|D|}\,t/(1-t)^2$. The stabilisers of the form and its
root agree. Thus the only negative elliptic index is $-k$.
In ordinary Laurent coordinates the coefficient of
$(z-w)^{-k}$ is $\ii^{-k}$.
At level one this identifies the meromorphic cusp forms of
Bengoechea~\cite{Ben} with individual elliptic Poincar\'e series.

There is also a direct construction from a half-integral-weight
parabolic series. For the trivial twist at $N=1$ and even $k\ge2$
one has
\begin{equation}\label{eq:Zagier}
 \Phi_k\left(P_{k+1/2,D/4}\ve_{D\bmod2}\right)=
 \frac{(k-1)!}{2(2\pi\ii)^k}
 \begin{cases}
  f_{k,D},&D>0,\\
  2|D|^{-k/2} f_{k,D},&D<0 .
 \end{cases}
\end{equation}
For a general twist and an admissible index $m\ne0$ use the
central projection $A=(\ve_\mu+(-1)^k\varepsilon\ve_{-\mu})/2$,
where $m\in\ZZ+\varepsilon\mu^2/(4N)$. Formula \eqref{eq:parabolic} gives
\begin{equation}\label{eq:twistedZagier}
 \Phi_k(P_{\kappa,m}A)=
 C_{k,D_0}(k-1)!\left(\frac{N\delta}{\pi}\right)^k
 \sum_{R\in\mathcal Q_{4N\delta m,N,-\varepsilon r\mu}}
                    \frac{\chi_{D_0}(R)}{R(z,1)^k}.
\end{equation}
The sum for $-\mu$ reduces to that for $\mu$ by $R\mapsto-R$.
The discriminant on the right is $4N\delta m$. At full level
with trivial twist both signs contribute to a negative
discriminant, which gives the factor $2$ in \eqref{eq:Zagier}.

For completeness the common lower cutoff in \eqref{eq:parabolic}
can be removed termwise here. For fixed nonzero discriminant the
number of forms $R=[a,b,c]$ of norm $\|R\|=|a|+|b|+|c|\le H$
is $O_\epsilon(H^{1+\epsilon})$. Fixing $b$ leaves a divisor
problem for $a,c$, and the exceptional product zero contributes
$O(H)$ forms. On compact sets away from the roots, $|R(z,1)|$
is bounded below by a positive multiple of $\|R\|$ for large
$\|R\|$, by \eqref{eq:pP}.
The resulting sum is absolutely convergent even for $k=2$.
For $m>0$ the sum vanishes at every cusp. In a fixed scaled cusp,
the quadratic coefficient is either zero or bounded away from
zero, and the coefficients have bounded denominators. If the
quadratic coefficient is nonzero, completing the square gives
$|R(z,1)|\gg |a|+|b|+|c|$ for bounded $x$ and large $y$,
uniformly for this discriminant. In the linear case the slope has fixed
nonzero absolute value and the same bound holds. Since each
term tends to zero, dominated convergence proves the assertion.

Formula \eqref{eq:twistedZagier} specifies precisely which classes
are selected by the congruence and the genus character. In the
other direction the Shintani and residue formulas apply to
one class at a time.

The same count as in the Hecke identity gives a useful relation
among the discriminant sums.

\begin{corollary}
Let $k\ge2$ and $p$ be an odd prime. For a negative discriminant
$-d$,
\begin{equation}\label{eq:classHecke}
 T_p f_{k,-d}=p^{k-1}f_{k,-p^2d}
     +p^{k-1}\left(\frac{-d}{p}\right)f_{k,-d}
     +p^k f_{k,-d/p^2},
\end{equation}
where the last term is zero if $p^2\nmid d$.
\end{corollary}
\begin{proof}
Omit the factor $d^{k/2}$ in \eqref{eq:class} for the moment.
In the proof of \eqref{eq:heckeKernel} take $N=1$, $q(X)=-d/4$
and use $Q_X(z,1)^{-k}$ with $Q_X$ positive definite. Conjugation
by $g$ preserves definiteness. Each $Y=g^{-1}Xg$ contributes
$p^{k-1}Q_Y(z,1)^{-k}$ with the multiplicity computed there.
The first contribution has $pY$ integral, so rewriting in terms
of $Q_{pY}$ gives the factor $p^{2k-1}$. The middle contribution
has integral $Y$ and multiplier $p^{k-1}(\frac{-d}{p})$. The
last has integral $Y/p$ and multiplier $p^{k-1}p\,p^{-k}=1$
after rewriting in terms of $Q_{Y/p}$. Restoring the three
discriminant factors gives \eqref{eq:classHecke}.
\end{proof}

\subsection{The Shintani lift of one class}

Fix the class of $Q$ under $\Gamma$. Since there is just one negative
elliptic coefficient in \eqref{eq:classP}, formula
\eqref{eq:ellRes} reduces to
\begin{equation}\label{eq:CMres}
 \Res_{\Gamma,w}(f_{k,Q}^{(N)},U)=
 \frac{(-1)^k\ii}{2^{k-1}(k-1)!\,\omega_w}
                        (R_{2-2k}^{k-1}U)(w).
\end{equation}
Here $U$ has weight $2-2k$ and we use the averaged derivatives
on a wall.

Theorem~\ref{thm:shintani} now gives the differential equation
\begin{equation}\label{eq:classSh}
 \partial_{\bar\tau}\ISh(f_{k,Q}^{(N)})=
 \frac{(-1)^k\pi\ii}{2^k\sqrt{N\delta}\,(k-1)!\,\omega_w v^2}
                  \left.R_{2-2k,z}^{k-1}\Theta_k^*(z,\tau)\right|_{z=w}.
\end{equation}
In \eqref{eq:ellSh} only $a=k$ contributes. At level one, summing
\eqref{eq:classSh} over the positive classes of discriminant $D$
gives the differential equation for the lift of $f_{k,D}$.

Use the incomplete beta function of Bringmann, Kane and
Kohnen~\cite[(1.3)]{BKK},
\[
 \psi(v)=\frac12\int_0^v u^{k-3/2}(1-u)^{-1/2}\dd u,\qquad
 \psi(1)=\frac{\pi}{2^{2k-1}}\binom{2k-2}{k-1}.
\]

\begin{theorem}\label{thm:individual}
For $m>0$ admissible in component $\mu$ put $D=4N\delta m$.
Then
\begin{align}
 \tr_{f_{k,Q}^{(N)},D_0}(m,\mu)
 ={}&\frac{(-1)^k\pi}{2^{k-1}(k-1)!\,\omega_w\psi(1)}
 \sum_{R\in\mathcal Q_{D,N,-\varepsilon r\mu}}\chi_{D_0}(R) \notag\\
 &{}\cdot\left[
 R_{2-2k,z}^{k-1}\left\{\sgn R_z\,R(z,1)^{k-1}
        \psi\left(\frac{Dy^2}{|R(z,1)|^2}\right)\right\}
                  \right]_{z=w}^{\rm av}.                \label{eq:classTrace}
\end{align}
The series converges absolutely. At $R_w=0$ one differentiates
the two analytic continuations first and then takes their mean.
\end{theorem}
\begin{proof}
The class series is orthogonal to holomorphic cusp forms of
weight $2k$ in the circular regularisation. Indeed unfold
\eqref{eq:classP} against such a form. The angular integral
contains $t^{-k}$ times a power series in $\bar t$ and hence
vanishes on each circle. At the outer boundary the invariant
norm of the cusp form is bounded and $2k>2$. Consequently the
pairing with \eqref{eq:twistedZagier} is zero for $m>0$.
There is no CM term in Theorem~\ref{thm:adjoint} for this input.

With the seed $A$ in \eqref{eq:twistedZagier} it follows that $(P_{\kappa,m}A,\ISh(f_{k,Q}^{(N)}))_\kappa=0$.
To unfold this pairing, note that $\ISh(f_{k,Q}^{(N)})$ decays at the
cusp. On a compact neighbourhood of its input pole the theta
series and derivatives decay exponentially as $v$ tends to
infinity. Split each of the finitely many scaled cusp regions at height
$v^{1/4}$. Below this height the least nonzero majorant is
$\gg v^{-1/2}$, and above it the exponential decay of $f_{k,Q}^{(N)}$
absorbs every polynomial bound on the kernel. The invariant
norm of the Shintani lift is therefore bounded. At the bottom
of the unfolded strip use $\kappa>2$, as in
Proposition~\ref{prop:unfoldP}. Taking the complex conjugate
after unfolding gives
\[
 \int_0^\infty b_\mu(m;v)\,e^{-4\pi mv}v^{k-3/2}\dd v=0
                \qquad\text{for } f=f_{k,Q}^{(N)}.
\]
Substitute \eqref{eq:shcoeff} and divide by the integral of
$e^{-4\pi mv}v^{k-3/2}$. Set $s=4\pi mv$ and $t=R_z/\sqrt D$.
The integral needed for the smooth factor is
\begin{equation}\label{eq:betaMean}
 \frac{\int_0^\infty e^{-s}s^{k-3/2}
            (\sgn t-\erf(t\sqrt s))\dd s}{\Gamma(k-1/2)}
   =\sgn t\,\frac{\psi(1/(1+t^2))}{\psi(1)} .
\end{equation}
In fact both sides tend to zero at either end of the real line
and have derivative $-(1+t^2)^{-k}/\psi(1)$ away from zero.
At zero the two one-sided continuations differ by the constant
$2$ and the mean is zero. The same continuations, multiplied by
$R(z,1)^{k-1}$, give exactly the averaged derivative in
\eqref{eq:classTrace}. By \eqref{eq:pP},
$1/(1+t^2)=Dy^2/|R(z,1)|^2$.

To interchange the sum and the integral, note that
$|R_z|\asymp\|R\|$ near $w$ for all sufficiently large $\|R\|$,
and the sign then stays fixed. The integrated error function
tail is $O(|R_z|^{1-2k})$, also as an absolute bound before
summing. For a differentiated Gaussian, substitution $s=v R_z^2$
gives the same estimate, since the derivatives of $R_z$ are
$O(\|R\|)$. Multiplication by $R(z,1)^{k-1}$ and its derivatives
leaves $O(\|R\|^{-k})$. The count following
\eqref{eq:twistedZagier} proves convergence. Finally
\eqref{eq:CMres} evaluates the residue left by \eqref{eq:betaMean}.
The factor $-\pi\ii$ from \eqref{eq:shcoeff} gives the stated
constant.
\end{proof}

At full level we write $\tr_{f,D_0}(\ell)=
\tr_{f,D_0}(\ell/4,\ell\bmod2)$ for $\ell>0$ with
$\ell\equiv0,\varepsilon\pmod4$, as in \cite{ABS}.
When $N=D_0=r=1$, $k$ is even and $D$ is nonsquare, the series
inside the raising operator in \eqref{eq:classTrace} is
$\pi\binom{2k-2}{k-1}D^{k-1/2}\mathcal F_{1-k,D}$ by
\cite[(1.4)]{BKK}. Thus
\[
 \tr_{f_{k,Q}}(D)=
 \frac{2^k\pi D^{k-1/2}}{(k-1)!\,\omega_w}
              (R_{2-2k}^{k-1}\mathcal F_{1-k,D})^{\rm av}(w).
\]
This is the sum over classes of the cycle formula of
L\"obrich and Schwagenscheidt~\cite[Corollary~4.3]{LS1}
after conversion of the normalisations. The unfolding above
also applies to square discriminants. The function
$\mathcal F_{1-k,D}$ enters only in identifying the resulting
beta integral.

If two positive definite forms are multiples of the same
primitive form, their normalised class series coincide.
In the parabolic lift the two indices can still be different,
a distinction needed for the correction in \eqref{eq:adj}.

\subsection{The negative coefficients and higher Green functions}

The pairing that vanished at a positive index in the preceding
proof gives a higher Green function at a negative index.
This relation was studied by Bringmann, Kane and
von Pippich~\cite{BKP} and Zemel~\cite{Zemel}. We compute it here
from the Shintani coefficient with the two finite parts of
Theorem~\ref{thm:adjoint}. In particular the computation fixes
the value to use at a coincident root.

Write $\mathsf Q_n(t)$ for the Legendre function of the second
kind on $t>1$, normalised by
$\mathsf Q_0(t)=\tfrac12\log((t+1)/(t-1))$. For either sign of a
definite form $R=[a,b,c]$ of discriminant $-d$ put
\[
 t_R(z)=\frac{|R_z|}{\sqrt d}
   =1+\frac{|z-z_R|^2}{2y\Im z_R}=\cosh d_{\HH}(z,z_R),
 \qquad \sgn R=\sgn a .
\]
Summing $\mathsf Q_{k-1}(t_R(z))$ over a positive class gives
the orbital expression for the higher Green function with each
distinct root counted once.

\begin{theorem}\label{thm:green}
Let $m<0$ be admissible in component $\mu$ and put
$-d=4N\delta m$. For $w=z_Q$ one has
\begin{align}
 &\FP\left(d^{k/2}\sum_R \frac{\chi_{D_0}(R)}{R(z,1)^k},
                        f_{k,Q}^{(N)}\right)_{2k}\notag\\
 &\qquad=\frac{(-1)^{k-1}\pi}{2^{2k-3}\omega_w}\binom{2k-2}{k-1}
 \sum_{\substack{R\\ z_R\ne w}}\chi_{D_0}(R)(\sgn R)^k
                    \mathsf Q_{k-1}(t_R(w)).             \label{eq:greenPair}
\end{align}
Both sums are over $R\in\mathcal Q_{-d,N,-\varepsilon r\mu}$.
The exclusion is by equality of roots, even when $Q$ and $R$
have different discriminants.
\end{theorem}

For $N=D_0=r=1$ and even $k$ both signs give the same
contribution. Dividing by two gives
\[
 \FP(f_{k,-d}, f_{k,Q})_{2k}=
 \frac{(-1)^{k-1}\pi}{2^{2k-3}\omega_w}\binom{2k-2}{k-1}
 \sum_{\substack{R\in\mathcal Q_{-d}^+\\z_R\ne w}}
                    \mathsf Q_{k-1}(t_R(w)).
\]
When $\mathcal Q_{-d}^+$ consists of the single class $[Q]$,
this is the regularised self-pairing of $f_{k,Q}$.

\begin{proof}
Take $F=P_{\kappa,m}A$ from \eqref{eq:twistedZagier} in
\eqref{eq:adj}. Divide both sides by
$C_{k,D_0}(k-1)!(N\delta/(\pi\sqrt d))^k$.
On unfolding the half-integral-weight pairing and changing the
original height to $N\delta v$, we obtain
\begin{equation}\label{eq:negUnfold}
 \frac{\pi^k d^{k/2}}{(k-1)!}\,
 \FP_T\int_0^{T/(N\delta)}
    \overline{b_\mu(m;N\delta v)}e^{\pi d v}v^{k-3/2}\dd v ,
\end{equation}
to which the rescaled local term of \eqref{eq:adj} must be
added. Here $b_\mu$ is the coefficient in \eqref{eq:shcoeff}
for $f=f_{k,Q}^{(N)}$. At the bottom
of the strip the estimate in Theorem~\ref{thm:individual} still
applies. The top integral is taken over one period before the
finite part.

Put $n=k-1$. We compute the contribution of one $R$, removing
the factor $\chi_{D_0}(R)(\sgn R)^k$. We may then assume
$R$ is positive definite, since replacing $R$ by $-R$ changes
the polynomial of degree $n$ by $(-1)^n$ and reverses the sign
of the error function difference. By \eqref{eq:shcoeff} and
\eqref{eq:CMres} the resulting term in $b_\mu(m;N\delta v)$ is
\[
 \frac{(-1)^n\pi}{2^n n!\,\omega_w}
   \left.R_{-2n,z}^{n}
       \left(R(z,1)^n\erfc(\sqrt{\pi d v}\,t_R(z))\right)\right|_{z=w}.
\]
For a smooth function $U$ the raised expression with $U(t_R)$
in place of the error function is
\begin{equation}\label{eq:radial}
 (-1)^n d^{n/2}
 \left.\frac{d^n}{dt^n}\left((t^2-1)^n U(t)\right)\right|_{t=t_R(w)} .
\end{equation}
To prove this, use the holomorphic Taylor coefficient in the
disc variable $\xi=X_w(z)$, with $\bar\xi=0$. Write
$\lambda=\overline{R(w,1)}/(h\sqrt d)$ and $t=t_R(w)$.
Then $t_R(z)=t-\lambda\xi$ and
\[
 (1-\xi)^2 R(z,1)
       =h\sqrt d\,\frac{(t-\lambda\xi)^2-1}{\lambda}.
\]
Extraction of $\xi^n$ gives \eqref{eq:radial}. At $\lambda=0$
the identity follows by continuity. In particular these
contributions are real.

For $t>1$, differentiation in $t$ and decay at infinity give
\[
 \int_0^\infty e^{\pi d v}v^{k-3/2}\erfc(\sqrt{\pi d v}\,t)\dd v
     =\frac{2n!}{\pi^k d^{k-1/2}}\int_t^\infty
                                     \frac{\dd u}{(u^2-1)^{n+1}}.
\]
The estimate in Theorem~\ref{thm:individual} justifies
termwise integration off $z_R=w$, since $t^2-1$ is comparable
to $t^2$ for large $\|R\|$. The elementary identity
\[
 \frac{d^n}{dt^n}\left((t^2-1)^n
          \int_t^\infty\frac{\dd u}{(u^2-1)^{n+1}}\right)
   =(-1)^n\frac{(2n)!}{2^n n!}\mathsf Q_n(t)
\]
follows by writing the expression inside the derivative as $V$.
Differentiate $(t^2-1)V'=2ntV-1$ a further $n+1$ times.
This gives Legendre's equation for $V^{(n)}$.
The asymptotics $V(t)\sim1/((2n+1)t)$ and
$\mathsf Q_n(t)\sim 2^n(n!)^2t^{-n-1}/(2n+1)!$ fix the
factor. Inserting these evaluations in \eqref{eq:negUnfold}
gives the right side of \eqref{eq:greenPair}.

If $z_R=w$, formula \eqref{eq:radial} at $t=1$ leaves
$\pi d^{n/2}\erfc(\sqrt{\pi d v})/\omega_w$ in the coefficient.
For $0<\Re s<1/2$,
\[
 \int_0^\infty u^{s-1}e^u\erfc(\sqrt u)\dd u
                   =\frac{\Gamma(s)}{\cos(\pi s)}.
\]
Indeed $e^u\erfc(\sqrt u)=(2/\pi)\int_0^\infty
e^{-ut^2}(1+t^2)^{-1}dt$, as follows by differentiation in $u$.
Use Mellin continuation to $s=n+1/2$, retaining the cutoff
$u=\pi dT/(N\delta)$. The coefficient of the simple pole is
$(-1)^{n+1}\Gamma(n+1/2)/\pi$, so the change of scale subtracts
this coefficient times $\log(\pi d/(N\delta))$ from the Mellin finite
part. The contribution in \eqref{eq:negUnfold} is
\[
 \frac{(-1)^{n+1}\pi}{4^n\omega_w}\binom{2n}{n}
                \left(2H_{2n}-H_n-\gamma-\log\frac{4\pi d}{N\delta}\right).
\]
Here we used $\Gamma'(n+1/2)/\Gamma(n+1/2)
=2H_{2n}-H_n-\gamma-2\log2$.
For the same positive $R$ the two elliptic coefficients in
the rescaled local term of \eqref{eq:adj} are both $(2h)^k$
by \eqref{eq:classP}. Since $16\pi|m|=4\pi d/(N\delta)$,
that term cancels the displayed expression. Restoring
$\chi_{D_0}(R)(\sgn R)^k$ and summing proves \eqref{eq:greenPair}.
\end{proof}

\subsection{A finite formula, including square indices}

Let $Q$ have negative discriminant $D$, and keep $w=z_Q$ and
$h=\Im w$. For a fixed $\mu,m$ we sum over
$R\in\mathcal Q_{4N\delta m,N,-\varepsilon r\mu}$.
A prime on a sum over $n\ge0$ gives half weight to $n=0$.

\begin{theorem}\label{thm:rational}
Let $k\ge2$ and let $G$ be weakly holomorphic of weight $3/2-k$
and type $(\rho_N^\varepsilon)^\vee$. In a chamber,
\begin{align}
 \Phi^*_{1-k}(G)(z)
 ={}&\frac{4(-1)^{k+1}\delta^{k-1}}{k}
      \sum_{n\ge0}' c_{G,rn}(-m_n)\sum_{j\bmod\delta}\chi_{D_0}(j)
      \notag\\
 &\hspace{14mm}{}\cdot
 B_k\left(nz+\frac{j}{D_0}-\left\lfloor nx+\frac{j}{D_0}\right\rfloor\right)
      \notag\\
 &-4\sum_{\mu}\sum_{m>0}c_{G,\mu}(-m)
     \sum_{\substack{R=[a,b,c]\\a>0,\ R_z<0}}
                      \chi_{D_0}(R)R(z,1)^{k-1}.            \label{eq:finite}
\end{align}
Here $B_k(t)$ is the Bernoulli polynomial. With $f=f_{k,Q}^{(N)}$,
\begin{equation}\label{eq:finiteTrace}
 \sum_\mu\sum_{m>0} c_{G,\mu}(-m)\tr_{f,D_0}(m,\mu)
     =\frac{(-1)^k\pi}{2^{k-1}(k-1)!\,\omega_w}
                 (R_{2-2k}^{k-1}\Phi^*_{1-k}(G))^{\rm av}(w).
\end{equation}
If the coefficients of $G$ of nonpositive index are rational,
then the sum in \eqref{eq:finiteTrace} belongs to
\[
 \begin{cases}
  \displaystyle\frac{\pi}{\sqrt{|D|}}\,\QQ,& k\ \text{even},\\
  \pi\QQ,& k\ \text{odd}.
 \end{cases}
\]
This includes square discriminants and poles on the cycles.
\end{theorem}

\begin{proof}
The endpoint terms in \eqref{eq:dualFourier} vanish.
For $n>0$ combine the terms for $n$ and $-n$ using
$c_{G,-rn}(-m_n)=(-1)^k\varepsilon c_{G,rn}(-m_n)$.
Expanding \eqref{eq:J} at $h=\infty$ gives the coefficient
of $c_{G,rn}(-m_n)$ in the form
\[
 \frac{4(k-1)!\,\ii^k\delta^{k-1}}{(2\pi)^k}
 \sum_{\ell=0}^{k-1}\frac{(-2\pi ny)^\ell}{\ell!}
 \sum_{d\ne0}\frac{\overline{\mathfrak g_{D_0}}\chi_{D_0}(d)
                                  e(dnx)}{d^{k-\ell}} .
\]
For $n=0$ this expression is taken with half weight, by
the same parity relation. Replace
$\overline{\mathfrak g_{D_0}}\chi_{D_0}(d)$ by
$\sum_{j\bmod\delta}\chi_{D_0}(j)e(dj/D_0)$.
The Bernoulli series in the proof of Proposition~\ref{prop:dual}
and the identity
\[
 \sum_{\ell=0}^{k-1}\binom{k}{\ell}(\ii ny)^\ell
                  B_{k-\ell}(\{t\})
       =B_k(\{t\}+\ii ny)-(\ii ny)^k
\]
give the first two lines of \eqref{eq:finite} up to a multiple
of $y^k$. For a nontrivial character this multiple is zero by
the sum over $j$. For $D_0=1$ the multiple after inclusion of
the unary integral is zero by holomorphicity in the strip.

Descend along a vertical line of fixed $x$ starting high in the
cusp. For $a>0$, crossing from $R_z>0$ to $R_z<0$ changes
the corresponding term of \eqref{eq:walls} by
$-2c_{G,\mu}(-m)\chi_{D_0}(R)R(z,1)^{k-1}$. The term for
$-R,-\mu$ gives the same change. This proves the last line,
which is finite since $R_z<0$ implies
$(2ax+b)^2+4a^2y^2<4N\delta m$. The trace identity follows from
\eqref{eq:reciprocity} and \eqref{eq:CMres}.

To see explicitly what happens at a wall, for a polynomial $P$
of degree at most $2k-2$ one has
\begin{equation}\label{eq:middle}
 (R_{2-2k}^{k-1}P)(w)=\frac{(k-1)!}{h^{k-1}}
 [t^{k-1}](1-t)^{2k-2}P\left(\frac{w-\bar w t}{1-t}\right).
\end{equation}
When $R_w=0$, the quadratic polynomial
$(1-t)^2R((w-\bar w t)/(1-t),1)$ has zero linear coefficient.
For even $k$ its $(k-1)$-st power has zero middle coefficient.
The jump across a vertical wall is also a multiple of the
$(k-1)$-st power of the corresponding linear form, by the
translation law for $B_k$. Thus either side gives the same
raised value when $k$ is even. For odd $k$ we retain the
average, taking it separately for each incident form.

The chamber polynomials have rational coefficients under
the stated hypothesis, and the averaged polynomial at a wall
has the same property. The middle coefficient in \eqref{eq:middle}
belongs to $\QQ(w)$ and is real, since conjugation reverses the
list of coefficients of the polynomial of formal degree $2k-2$.
Hence it is rational. Now $h=\sqrt{|D|}/(2a)$ for the leading
coefficient $a$ of $Q$. Consequently $h^{1-k}$ is rational for
odd $k$, and $\sqrt{|D|}h^{1-k}$ is rational for even $k$.
\end{proof}

At $N=D_0=r=1$ write $c_G(-d/4)=c_{G,d\bmod2}(-d/4)$ for
$d\equiv0,1\pmod4$ and $\tr_f(d)=\tr_{f,1}(d)$. For even $k$
the Bernoulli part of \eqref{eq:finite} becomes
\[
 -\frac{2B_k(0)}k c_G(0)
 -\frac4k\sum_{n>0}c_G(-n^2/4)B_k(nz-\lfloor nx\rfloor).
\]
For nonsquare indices away from the walls the theorem recovers
the rationality formula of \cite[Theorems~1.1 and 1.2]{ABS} in
the normalisation \eqref{eq:class}. If $G$ has interior poles,
\eqref{eq:reciprocity} and \eqref{eq:CMres} give the additional term
$-2\pi\ii\sum_{\mathfrak p}\Res_{\mathfrak p}(G,\ISh(f))$
in \eqref{eq:finiteTrace}, and one uses \eqref{eq:dualFourier}
for the lift on the right.

\subsection{Class forms as half-integral-weight inputs}

We now take the class $[Q]$ in the variable $\tau$ at full level.
Here $\omega_w$ is the stabiliser order in $\PSL(\ZZ)$, while
$N$ is arbitrary. Let $A$ be weakly
holomorphic of weight $\kappa-2\ell$ and type
$\rho_N^\varepsilon$, with $\ell\ge2$. The product
$F=f_{\ell,Q}A$ has weight $\kappa$. At $w=z_Q$ apply
\eqref{eq:CMres} with $k$ replaced by $\ell$ to the residue in
\eqref{eq:dS}. In terms of the $\bar z$-derivative this gives
\begin{align}
 y^2\partial_{\bar z}\Phi_k(f_{\ell,Q}A)(z)
 ={}&\frac{2\pi C_{k,D_0}(-1)^\ell\ii\,y^{2-2k}}
               {2^{\ell-1}(\ell-1)!\,\omega_w}\notag\\
 &{}\cdot
 \left.R_{2-2\ell,\tau}^{\ell-1}
    \left(v^{\kappa-2} A\cdot\overline{\Theta_k^*(z,\tau)}\right)
                                               \right|_{\tau=w}.
                                                     \label{eq:classInput}
\end{align}
This lift is meromorphic precisely when $A^{\rm inv}$ vanishes
to order at least $\ell$ at $w$, by
Theorem~\ref{thm:main}. All its Fourier corrections follow from
\eqref{eq:endpoint} and the single polar seed \eqref{eq:classP}.
For $D<0$ one obtains the corresponding identities for
$f_{\ell,D}$ by adding over classes, with the vanishing
condition at each root.

For example $A=\theta_{N,0}$ and $D_0=r=1$ give inputs
$f_{\ell,Q}\theta_{N,0}$ of weight $2\ell+1/2$. Their lifts
are real analytic on all of $\HH$ since the inputs vanish at
infinity. They are never holomorphic, since the zeroth unary
component $\sum_{n\in\ZZ}e(Nn^2\tau)$ is nowhere zero by the
triple product formula. Here $f_{\ell,Q}$ supplies a pole of the
input. In \eqref{eq:Zagier} the same family occurs on the target side.

\section{Weight one half and the product}\label{sec:product}

Take $k=0$ and let $F$ have weight $1/2$ and type
$\rho_N^\varepsilon$. We retain the twisting data $D_0,r$.
The additive integral \eqref{eq:additive} has the logarithmic
terms \eqref{eq:logCM}. By \eqref{eq:laplace} the remaining
interior pole contributions to its Laplacian are real analytic.

Use \eqref{eq:endpoint} with $k=0$. Both signs of $j\ne0$
now give $I_{0,j}(\infty,y)=e^{-2\pi|j|y}$. The Weyl exponent
in the positive ray is
\[
 \varrho_F=
 \begin{cases}
 \displaystyle\frac{\sqrt N}{8\pi}
            \FP(F^{(r)},\theta_{N,0})_{1/2},&D_0=1,\\
 0,&D_0\ne1 .
 \end{cases}
\]
For $F_b(-\bar\tau)=\overline{F_b(\tau)}$ and $Ny^2>\delta M$,
put $q_z=e(z)$ and define the product
\begin{align}
 \Psi_{D_0,r}(z,F)={}&q_z^{\varrho_F}
   \exp\left(-\frac{\overline{\mathfrak g_{D_0}}}{2}
      \sum_{d\ge1}\frac{\chi_{D_0}(d)}d\mathcal E_{d,0}(y)\right)\notag\\
 &{}\cdot\prod_{n\ge1}\left[
    \prod_{a\bmod\delta}\left(1-e\left(nz+\frac{a}{D_0}\right)\right)^{
                        \chi_{D_0}(a)c_{rn}(m_n)}\right.\notag\\
 &\hspace{15mm}\left.{}\cdot
   \exp\left(-\overline{\mathfrak g_{D_0}}\sum_{d\ge1}
     \frac{\chi_{D_0}(d)e(dnx)}d\mathcal E_{d,n}(y)\right)
                       \right].                         \label{eq:product}
\end{align}
Use the logarithms of the elementary factors tending to zero
at infinity and add the logarithms within each bracket before
summing over $n$. At $D_0=r=1$ this is the product of
\cite[\S8]{Ell} in the present coordinates.

\begin{theorem}\label{thm:product}
The grouped logarithm in \eqref{eq:product} converges locally
normally with all derivatives. The norm identity is
\begin{align}
 \Phi_{D_0,r}(z,F)={}&-4\log|\Psi_{D_0,r}(z,F)|\notag\\
 &+c_0(0)
 \begin{cases}
  \gamma-\log(4\pi Ny^2),&D_0=1,\\
  2\overline{\mathfrak g_{D_0}}L(1,\chi_{D_0}),&D_0\ne1 .
 \end{cases}                                            \label{eq:norm}
\end{align}
There exists a nonvanishing holomorphic function $H$ on a
nonempty open subset of the product region with
$|\Psi_{D_0,r}|=|H|$ if and only if $F^{\rm inv}$ is weakly
holomorphic.
\end{theorem}

\begin{proof}
The row unfolding of Theorem~\ref{thm:fourier} applies with the
polynomial $1$. The zero orbit contributes $8\pi\varrho_F y$.
By Lemma~\ref{lem:constant} the constant periods at $n=0$ give
the last term of \eqref{eq:norm}. The remaining terms are
\[
 2\overline{\mathfrak g_{D_0}}\sum_{d\ge1}\sum_{n\in\ZZ}
 \frac{\chi_{D_0}(d)}d e(dnx)
 \left\{\mathbf1_{n\ne0}c_{rn}(m_n)e^{-2\pi d|n|y}
                           +\mathcal E_{d,n}(y)\right\}.
\]
Here $2\overline{\mathfrak g_{D_0}}$ is the reciprocal of
$C_{0,D_0}$. The estimates following \eqref{eq:strip} apply
unchanged. The reflection hypothesis makes the horizontal
periods real, including their point masses, and $\varrho_F$ is
real by the same reflection. The terms for opposite $n$ are
conjugate since $F_{-b}=\varepsilon F_b$ and
$\mathfrak g_{D_0}=\varepsilon\overline{\mathfrak g_{D_0}}$.
In particular $F_0=0$ for $D_0<0$. Now use
\[
 \sum_{a\bmod\delta}\chi_{D_0}(a)e(da/D_0)
         =\overline{\mathfrak g_{D_0}}\chi_{D_0}(d)
\]
in the logarithmic series for each $n>0$. This gives
\eqref{eq:product} and \eqref{eq:norm}.

We also prove the weight-zero assertion of
Theorem~\ref{thm:main}\textup{(iv)}, allowing complex inputs.
If the additive lift has constant Laplacian on an open set,
it has the same constant Laplacian off the locally finite
CM set by real analyticity. For $j\ne0$ this gives the
homogeneous equation $a_j''(y)=4\pi^2 j^2 a_j(y)$ for its
$j$-th Fourier coefficient. By decay, $a_j(y)$ is a constant
multiple of $e^{-2\pi|j|y}$. Its polar correction is
$O(e^{-c_j y^2})$ by \eqref{eq:asymptotic}, so this correction
must vanish. The proof of Lemma~\ref{lem:negative} applies
after removal of the complete terms. Lemma~\ref{lem:separate}
applied to $F^{\rm inv}$ then removes all its interior poles.
Conversely, if $F^{\rm inv}$ is weakly holomorphic, applying
\eqref{eq:laplace} to $F^{\rm inv}$ gives the constant
$-2\,\mathbf1_{D_0=1}\,c_0(0)$. Under the reflection hypothesis
\eqref{eq:norm} therefore makes $\log|\Psi_{D_0,r}|$ harmonic
on an open set precisely in this case. Taking a local harmonic
conjugate proves the assertion about the modulus.
\end{proof}

If $F^{\rm inv}$ is weakly holomorphic with real coefficients
and integral coefficients of nonpositive index, the correction
terms vanish. By \cite[Theorem~13.3]{B} and
\cite[Theorem~6.1]{BO}, the product extends to a meromorphic
modular form with a unitary character. Its weight is $c_0(0)$
for $D_0=1$ and zero otherwise. Its order in a local coordinate
on $\HH$ is half the sum of the signed multiplicities
$\chi_{D_0}(Q)c_h(m)$ in \eqref{eq:logCM} over $m<0$.
If $F^{\rm inv}$ has an interior pole, even the local modulus
assertion fails, regardless of the integrality of the principal
part at the cusp.

\section{Examples}\label{sec:examples}

\subsection{Geodesics through CM points}

Take $N=D_0=r=1$. Let $Q=[a,b,c]$ be positive definite of
discriminant $d<0$. For $\ell>0$, $\ell\equiv0,1\pmod4$,
use the trace $\tr_f(\ell)=\tr_{f,1}(\ell/4,\ell\bmod2)$
with the orientation of Section~\ref{sec:shintani}.

\begin{corollary}\label{cor:weightfour}
For every such $\ell$ the number $\sqrt{|d|}\,\tr_{f_{2,Q}}(\ell)/\pi$
is rational. If $Q$ is reduced, the first trace is
\begin{equation}\label{eq:trace1}
 \FP\int_0^{\ii\infty} z f_{2,Q}(z)\dd z
   =\tr_{f_{2,Q}}(1)
   =\frac{2\pi(2a+2c-|b|)}{\omega_{z_Q}\sqrt{|d|}} .
\end{equation}
\end{corollary}

The integral in \eqref{eq:trace1} is the middle period studied
in \cite[Theorem~1.5]{LS2}. For closed geodesics see also the
individual cycle formulas in \cite{LS1} and the evaluation of
Siegel theta integrals along a cycle in \cite{Sc}.

\begin{proof}
For $k=2$ we need a form $G$ of weight
$-1/2$ and type $\rho_1^\vee$ with only one negative term,
$q^{-1/4}\ve_1$. Write $q=e(\tau)$ and let $\theta_0,\theta_1$
be the components of the unary series $\theta_{1,0}$ in
\eqref{eq:unary}. With the Dedekind eta function put
\begin{equation}\label{eq:unarydual}
 H=\eta^{-6}(-\theta_1\ve_0+\theta_0\ve_1),\qquad
 G=-24\,\eta^{-5}q\frac{d}{dq}(\eta^5 H).
\end{equation}
The determinant of $\rho_1$ is the multiplier of $\eta^6$,
since both take the value $\ii$ on $S$ and $T$. The alternating
pairing on $\CC^2$ identifies a vector $(a,b)$ with the covector
$(-b,a)$ and transforms by the determinant. Dividing by $\eta^6$
therefore gives $H$ weight $-5/2$ and type $\rho_1^\vee$. The derivative of the weight-zero vector
$\eta^5H$ has weight two with the same multiplier. This proves
the asserted transformation of $G$. Both forms are holomorphic
on $\HH$ since $\eta$ has no zeros there. Expanding gives
\begin{align*}
 H&=(-2-12q+O(q^2))\ve_0+q^{-1/4}(1+8q+O(q^2))\ve_1,\\
 G&=(10+108q+O(q^2))\ve_0+q^{-1/4}(1-64q+O(q^2))\ve_1.
\end{align*}
In particular $c_G(0)=10$.
In a reduced domain the nonvertical circles of discriminant one
have height at most $1/2$. Formula \eqref{eq:finite} gives
$\Phi^*_{-1}(G)(z)=2z(1-z)-2$ for $0<x<1$ above these circles,
and the translate of this polynomial for $-1<x<0$.

Let $Q=[a,b,c]$ be reduced positive definite of discriminant
$D<0$. Substituting these polynomials in \eqref{eq:finiteTrace}
gives the raised value
$4(|z_Q|^2-|\Re z_Q|+1)/\Im z_Q$, also on the vertical wall.
Since $|z_Q|^2=c/a$ and $\Re z_Q=-b/(2a)$, we obtain
\eqref{eq:trace1}. The primitive linear factors of a form of
discriminant one give a unimodular change of variables to
$[0,1,0]$. Its stabiliser is trivial in $\PSL(\ZZ)$ and its
cycle runs upwards on the imaginary axis.

More generally, for $d>0$, $d\equiv0,1\pmod4$, one can isolate
the $d$-th trace using the vectors in \eqref{eq:unarydual}.
Take $J=j-744=q^{-1}+O(q)$ and $J'= (2\pi\ii)^{-1}dJ/d\tau$.
For $d=4u+1$ start with $J^u G$. For $d=4u$, $u\ge1$,
start with
\[
 \frac{J^uG+J^{u-1}J'H}{12}.
\]
In the latter expression the terms of index $-u-1/4$ cancel
and the coefficient at $-u$ is one. In the former the leading
index is $-u-1/4$ with coefficient one. Subtracting the forms
already obtained for smaller $d$ leaves precisely the principal
part $q^{-d/4}\ve_{d\bmod2}$. The coefficients are rational.
Thus \eqref{eq:finiteTrace} gives the rationality of
$\sqrt{|D|}\tr_{f_{2,Q}}(d)/\pi$ for each $d$, also for squares.
\end{proof}

For instance, we can evaluate the square index $9$ from the
first geodesic alone. By Theorem~\ref{thm:hecke}, taking the
constant term in $v$ in \eqref{eq:Tp} gives
\[
 \tr_{f_{2,-3}}(9)+3\tr_{f_{2,-3}}(1)
     =\tr_{T_3 f_{2,-3}}(1)=3\tr_{f_{2,-27}}(1),
\]
where the last equality uses \eqref{eq:classHecke}. The reduced
positive forms of discriminant $-27$ are $[1,1,7]$ and
$[3,3,3]$. The latter gives the same class form as $[1,1,1]$.
Their first traces by \eqref{eq:trace1} are $10\pi/\sqrt3$
and $2\pi/\sqrt3$. Hence
\[
                         \tr_{f_{2,-3}}(9)=10\sqrt3\,\pi .
\]

An example at $\ii$ shows how the trace and the contribution of
an incident pole occur in the same coefficient. To isolate $d=4$
in the proof above, replace $G$ by
\[
                       \frac{JG+J'H}{12}+6G .
\]
The two expansions after \eqref{eq:unarydual} give the coefficient
$(-64-8)/12+6=0$ at $-1/4$ and the constant term
$(108+12)/12+60=70$. The only negative term is $q^{-1}\ve_0$.
In the chamber $0<x<1/2$, $y>1$,
\eqref{eq:finite} gives $-8z^2+4z-12$. At $\ii$ its raised value
is $40$, so \eqref{eq:finiteTrace} gives $\tr_{f_{2,-4}}(4)=10\pi$.

The four forms of discriminant $4$ incident at $\ii$ are
$\pm[0,2,0]$ and $\pm[1,0,-1]$. The Laurent coefficient of
$(z-\ii)^{-2}$ in $f_{2,-4}$ is $-1$. Each form contributes
$-2\pi\sqrt v$ by \eqref{eq:incident}. Consequently the coefficient
of $e(\tau)\ve_0$ in $\ISh(f_{2,-4})$ is
\[
             b_0(1;v)=10\pi-8\pi\sqrt v+O(\sqrt v\,e^{-\pi v}).
\]
For all the other forms $|Q_{\ii}|=|a+c|\ge1$, which gives the
error term by \eqref{eq:shcoeff}.

For an example in weight six take $k=3$, $D_0=-3$, $N=r=1$, and
$Q=[1,0,2]$. Then $w=\ii\sqrt2$ and $\omega_w=1$. Put
\[
       G=-\frac{J'}{E_4}\theta_{1,0}
         =(q^{-1}-238+O(q))\ve_0+
                         (2q^{-3/4}+O(q^{1/4}))\ve_1 .
\]
The quotient is regular at $\rho=(-1+\ii\sqrt3)/2$ because
$J'$ vanishes there to order two. Thus $G$ is weakly holomorphic
of weight $-3/2$ and type $\rho_1$. The two discriminants in
\eqref{eq:finite} are $12$ and $9$. Near the imaginary axis
the Bernoulli part is $104+24z^2$, using
$B_3(z+2/3)-B_3(z+1/3)=z^2-2/27$. The only form with positive leading coefficient
and $R_w<0$ is $[1,0,-3]$. The forms through $w$ are
$[1,\pm2,-2]$ and $[1,\pm1,-2]$ with positive leading
coefficient. Their characters are all one. By \eqref{eq:finite} the polynomial just
above $w$ on the imaginary axis and the change on descending
through $w$ are
\[
  -4z^4+48z^2+68,\qquad -24z^4+48z^2-96 ,
\]
respectively. Formula \eqref{eq:middle} gives the raised values
$504$ and $-456$ on the two sides. Their mean is $24$, hence
\[
       \tr_{f_{3,Q},-3}(4)+2\tr_{f_{3,Q},-3}(3)=-3\pi .
\]

\subsection{Class sums and adjunction at a common pole}

For $N=1$, write $\rho=(-1+\ii\sqrt3)/2$. The two negative
discriminants $-3,-4$ have one positive class each. Their
normalisations in \eqref{eq:classP} give
\begin{align}
 f_{2,[1,1,1]}&=\frac{4\pi^2}{9}
                       \left(\frac{E_6^2}{E_4^2}-E_4\right),&
 f_{2,[1,0,1]}&=\pi^2\left(\frac{E_4^4}{E_6^2}-E_4\right).
                                                     \label{eq:classes24}
\end{align}
To see this, the zeros of $E_4$ and $E_6$ at $\rho$ and $\ii$
are simple. Their derivatives there are $-2\pi\ii E_6(\rho)/3$
and $-\pi\ii E_4(\ii)^2$, respectively. Hence the leading
Laurent coefficients on the right are $-1$, as in
\eqref{eq:classP}. The stabilisers exclude the elliptic index
$-1$ in weight four. The differences are cusp forms of weight
four and consequently vanish. Formula \eqref{eq:Zagier} gives
the respective lifts at indices $-3/4$ and $-1$ by multiplying
\eqref{eq:classes24} by $-1/(12\pi^2)$ and $-1/(16\pi^2)$.

For the negative twist $D_0=-3$, $r=N=1$, return to $k=1$.
Take $F=E_4H$ with $H$ from \eqref{eq:unarydual}. Its
only negative term is $q^{-1/4}\ve_1$ and $c_0(0)=-2$.
Since $\mathfrak g_{-3}=\ii\sqrt3$ and
$L(0,\chi_{-3})=1/3$, \eqref{eq:expansion} gives constant
term $-1/3$. In \eqref{eq:principal} the two signed vectors
above $\rho$ give $\sqrt3/(2\pi(z^2+z+1))$. The ordinary
residue at $\rho$ is $1/(2\pi\ii)$. It follows that
\begin{equation}\label{eq:rhoExample}
                         \Phi_1(F)=-\frac{E_6}{3E_4},
\end{equation}
since the right side has this residue and there is no
holomorphic form of weight two on $\SL(\ZZ)$.

Replacing $E_4$ in $F$ by $E_6^2/E_4^2$ or $E_4^4/E_6^2$
adds a multiple of $f_{2,Q}H$ by \eqref{eq:classes24}. The
new lifts have the same CM principal part and limit $-1/3$ at
infinity as \eqref{eq:rhoExample}. Their differences from
\eqref{eq:rhoExample} are real analytic on $\HH$, with derivatives
given by \eqref{eq:classInput}. Since $\theta_0$ never vanishes,
$H$ is nonzero at both $\rho$ and $\ii$. Theorem~\ref{thm:main}
shows that neither new lift is meromorphic. Their zeroth Fourier
modes include the terms $\mathcal E_{d,0}(y)$ in \eqref{eq:expansion}.

For the same $F$ in \eqref{eq:rhoExample}, take the meromorphic
cusp form
\[
 f(z)=\frac{1}{2\pi\ii}\frac{d}{dz}
                   \log\frac{E_4(z)^3}{E_6(z)^2}.
\]
Its residues are $3/(2\pi\ii)$ at $\rho$ and $-2/(2\pi\ii)$
at $\ii$. Only $\rho$ contributes to \eqref{eq:adj}.
For $h=\Im\rho$ the two elliptic coefficients there are
$h/\pi$ and $3h/\pi$. Thus
\[
 \FP(\Phi_1(F),f)_2-\tfrac14\FP(F,\ISh(f))_{3/2}
                     =-\frac{\gamma+\log(4\pi)}{4\pi}.
\]
The same correction holds for both modified inputs since their
negative cusp coefficients agree with those of $F$.

\subsection{An elliptic series and a ramified twist}

Take $D_0=r=N=1$, $k=2$, $\mathfrak z=\ii\sqrt2$ and
$F=\tfrac12(2\ii\sqrt2)^{5/2}\Psi_{5/2,-1}^{\mathfrak z}\ve_1$. Its sole pole of
largest height on the translation cylinder is $\mathfrak z$.
Indeed $\Im(g\mathfrak z)=\sqrt2/(2c^2+d^2)$ for bottom row
$(c,d)$, and every other height is at most $1/\sqrt2$.
The residue at this pole is $2\ii\sqrt2\,\ve_1$. Thus the
frequency $-1$ of $\Phi_2(F)$ has leading term
\[
 -4\pi\sqrt2\, e^{\pi\sqrt2/2} I_{2,-1}(\sqrt2,y)
\]
by \eqref{eq:endpoint}. It is nonzero by \eqref{eq:asymptotic}.
For positive odd $n$ the same pole, on shifting the horizontal
period to $v=1$, gives
\[
 c_1(n^2/4)=4\pi\sqrt2\,e^{\pi\sqrt2 n^2/2}
                                +O(e^{\pi n^2/2}).
\]
The leading exponential cancels against the upper endpoint
contribution as in the proof of Theorem~\ref{thm:fourier}.
The convergent expansion holds on the whole upper half-plane
since $M=0$.

Now let $N=3$, $D_0=-3$, $r=3$ and $k=2$.
The nonzero elliptic series
$F=\Psi_{5/2,-1}^{\mathfrak z}(\ve_1-\ve_{-1})$
has the required central parity for $\rho_3^\vee$.
In \eqref{eq:sets} the components $h$ and $-h$ have identical
sets of forms because $r\equiv-r\pmod6$. Their theta sums
are equal, whereas the components of the input are opposite.
Thus $F^{\rm inv}=0$ and the lift is identically zero. This
explains the averaging in Theorem~\ref{thm:main}.

\subsection{A product of level two with twist \texorpdfstring{$-7$}{-7}}

Take $N=2$, $D_0=-7$ and $r=1$. The vector
$\ve_1-\ve_3$ has eigenvalues $e(-1/8)$ and $e(3/8)$
under $\rho_2^\vee(T)$ and $\rho_2^\vee(S)$, respectively.
These are the multipliers of $\eta^{-3}$. Thus
\[
 F=\frac{E_4^2}{E_6\eta^3}(\ve_1-\ve_3)
     =q^{-1/8}(1+987q+O(q^2))(\ve_1-\ve_3)
\]
has weight $1/2$. Its only interior pole modulo $\SL(\ZZ)$ is a
simple pole at $\ii$. The residue of $F_1$ on the translation
cylinder is $\ii/(\pi\eta(\ii)^3)$.

The cusp index $-1/8$ gives discriminant $-7$. The positive
forms of level two are represented by $[2,1,1]$ and $[2,-1,1]$.
Indeed there is one positive class at full level, and the two
isotropic lines modulo $2$ give the two level structures. Their
middle coefficients are distinct modulo $4$. Both genus
characters are one. The two signs of each form contribute
equally, so \eqref{eq:logCM} gives logarithmic terms
\[
       -2\log|2z^2+z+1|^2,\qquad 2\log|2z^2-z+1|^2
\]
at the respective roots. These are the multiplicities of a
simple zero and a simple pole in the norm identity.

There is no Weyl term and the product region is $y>\sqrt7/4$.
In the first positive mode the complete term is $987e^{-2\pi y}$.
The highest pole of $F_1$ gives, by \eqref{eq:endpoint},
\[
 \mathcal E_{1,1}(y)=-\frac{2e^{7\pi/4}}{\eta(\ii)^3}
          I_{0,1}(7,y)+o\big(I_{0,1}(7,y)\big)
                      \qquad(y\longrightarrow\infty),
\]
since all other translates have height at most $1/2$.
The multiplier of the sum of these terms in the additive lift
is $2\overline{\mathfrak g_{-7}}=-2\ii\sqrt7$. Thus the two CM
multiplicities are integral, yet the norm in \eqref{eq:norm}
cannot be the modulus of a meromorphic function on any open
set, by Theorem~\ref{thm:product}.

\appendix
\section{Partial Poisson summation}\label{app:rows}

For the form $q/\delta$ use coordinates $(A,b,c)$ with
$A=a/\delta$. The discriminant classes of $\delta L_N$ are
$(j,b_0,c_0)$ modulo $(\delta,2N\delta,\delta)$, where
$j\equiv a\pmod\delta$. Let $\varphi_\tau(A,b,c)$ denote the
summand in \eqref{eq:Theta} or \eqref{eq:Thetastar} before
multiplication by the genus character. We suppress $z$.
The $(c,d)$ row of the unprojected theta function is
\[
 \mathbf1_{c\equiv c_0\ (\delta)}e(-dj/\delta)
  \sum_{b\equiv b_0\ (2N\delta)}
       \int_{\RR}\varphi_\tau(A,b,c)e(dA)\dd A .
\]
Summing this expression over $c,d$ gives the prescribed
component by Poisson summation. After the weight and Weil slash
operations, $T$ sends the row to $(c,d-c)$ and $S$ to $(-d,c)$.

Indeed $T$ supplies $e(b^2/(4N\delta)-Ac)$ and the finite
diagonal factor in the slash supplies
$e(-b_0^2/(4N\delta)+jc_0/\delta)$. For $S$ the real Fourier
transform in the theta transformation has kernel
\[
 e(Ac'+A'c-bb'/(2N\delta)).
\]
Fourier inversion in $A$ sets $c'=-d$, leaving $e(cA')$.
Poisson summation in the middle coordinate gives its finite
Weil matrix. On the two outer coordinates the required finite
matrix identity is
\[
 \frac1\delta\sum_{j'\bmod\delta}
 e((j(-d)+j'c_0)/\delta)e(-cj'/\delta)
    =e(-dj/\delta)\mathbf1_{c\equiv c_0\ (\delta)} .
\]
The archimedean weight and phase are exactly those of the
harmonic theta transformation. For the conjugated kernel with
the same positive Fourier sign, conjugate the calculation and
replace $d$ by $-d$. Either action has the asserted row orbits.

For $c=0$, $b=\delta n$, the Fourier transform of the Gaussian
centred at $\delta n x$ can be computed with a variable $t$.
Completing the square gives
\[
 \int_{\RR} e^{-\pi v s^2/(N\delta y^2)+ts}e(ds/\delta)\dd s
 =\frac{\sqrt{N\delta}\,y}{\sqrt v}
       \exp\left(-\frac{\pi Nd^2y^2}{\delta v}
         +\frac{\ii Ndy^2 t}{v}+\frac{N\delta y^2t^2}{4\pi v}\right).
\]
This supplies the two moment computations in
\eqref{eq:strip} and \eqref{eq:J}.

\section{Gaussian integrals and the constant term}\label{app:gaussian}

Let $A=\sqrt{\pi N}\,y$ and $B=\sqrt{\pi/N}\,(j-t/(4\pi y))$.
Differentiation in $h$ and the limit at $h=0$ give
\[
 \sqrt N\,y\int_0^h e^{-A^2/v-B^2v}\frac{\dd v}{v^{3/2}}
  =\frac12\sum_{\sigma=\pm1}
              e^{2\sigma AB}\erfc(A/\sqrt h+\sigma B\sqrt h).
\]
For $j\ne0$ the complete expression, multiplied by $e^{t/2}$,
is $e^{-2\pi |j|y+(1+\sgn j)t/2}$ for real $t$ close to zero.
This proves \eqref{eq:complete}. Differentiating once before
passing to the limit, the two derivatives of the error functions
cancel. For $k\ge1$ this gives
\begin{equation}\label{eq:erfc}
 I_{k,j}(h,y)=\frac{e^{-2\pi j y}}2
  \left.\partial_t^{k-1}\right|_{t=0}
  \left[e^t\erfc\left(\sqrt{\frac{\pi N}{h}}\,y
      -\sqrt{\frac{\pi h}{N}}\left(j-\frac{t}{4\pi y}\right)\right)\right].
\end{equation}
For \eqref{eq:asymptotic}, the polynomial multiplying the
Gaussian in \eqref{eq:I} is $2^{-k}+O(y^{-1})$ uniformly on
$0\le v\le h$ for fixed $j,h$. Substitution
$s=\pi Ny^2(1/v-1/h)$ and dominated convergence give the first
term for $a=1$. For $a\ge2$ differentiate the integrand at the
upper endpoint. Each subsequent differentiation of the
exponential gives the leading factor $\pi Ny^2/h^2$.

\begin{lemma}\label{lem:constant}
For $k\ge1$ the common finite part of the $n=0$ constant periods
in \eqref{eq:strip} is $c_0(0)L(1-k,\chi_{D_0})/2$.
In the additive normalisation of Section~\ref{sec:product} the
corresponding contribution is the last term of \eqref{eq:norm}.
\end{lemma}
\begin{proof}
Insert $v^{-s}$ before rescaling $v=d^2 w/\delta$ in the
original strip, retaining the factor $c_0(0)$. For $\Re s$
large the resulting expression in the normalisation of
\eqref{eq:strip} is
\begin{equation}\label{eq:constantMellin}
 \frac{c_0(0)}{2^k\sqrt\pi}
 \left(\frac{\delta}{\pi Ny^2}\right)^s L(1-k+2s,\chi_{D_0})
 \sum_{a=0}^{\lfloor k/2\rfloor}
   \frac{k!(-1/4)^a\Gamma(s+1/2-a)}{a!(k-2a)!}.
\end{equation}
Indeed, expand the derivative at $j=0$ in \eqref{eq:I} and
integrate each monomial against $e^{-\pi Ny^2/w}w^{-3/2-s}$.
It remains to compare $\CT_{s=0}$ of \eqref{eq:constantMellin}
with $\FP_T$ for the sum up to the original height $T$.
We may assume $c_0(0)\ne0$, so $\chi_{D_0}(-1)=(-1)^k$.
Before rescaling, the sum over $d>0$ is half the sum over
nonzero integers of a Gaussian times $\chi_{D_0}(d)d^{k-2a}$.
Poisson summation in each residue class gives finitely many
powers of $v$ and an exponentially small remainder. For each
power the two operations agree by \cite[(A.2)]{Ell}. The
remainder is integrable near infinity uniformly for $s$ near
zero. This proves the comparison with the same $T$ for all $d$.

For $k\ge1$ the sum in \eqref{eq:constantMellin} at zero is
$\sqrt\pi\sum_a\binom{k}{2a}=2^{k-1}\sqrt\pi$.
For $k=0$ multiply \eqref{eq:constantMellin} by
$2\overline{\mathfrak g_{D_0}}$ for the additive lift. If
$D_0\ne1$ the factor $L(1+2s,\chi_{D_0})$ is regular at zero,
giving $2\overline{\mathfrak g_{D_0}}c_0(0)L(1,\chi_{D_0})$.
For $D_0=1$ the expansions
$\zeta(1+2s)=1/(2s)+\gamma+O(s)$ and
$\Gamma'(1/2)/\Gamma(1/2)=-\gamma-2\log2$ give the stated
constant.
\end{proof}

\section{Finite parts at a common pole}\label{app:local}

In the coordinate $t=X_w(z)$ write $t=s e^{\ii\theta}$.
A product of two meromorphic forms, one conjugated, gives
terms of the form $t^{-a}\bar t^{-b}$ times a smooth
density. Include the Jacobian in the smooth factor.
A Taylor term $t^i\bar t^j$ survives angular integration
only if $i-a=j-b$. Writing $n=i-a+1$, its radial integral is
\[
 \FP_\eta\int_\eta^R s^{2n-1}\dd s
 =\CT_{\lambda=0}\int_0^R s^{2n+2\lambda-1}\dd s
 =\begin{cases} R^{2n}/(2n),&n\ne0,\\
                 \log R,&n=0 .
   \end{cases}
\]
A Taylor expansion through degree $a+b$ leaves an integrable
remainder even for $\lambda$ near zero. This proves the
identity for the full density in the prescribed coordinate.
We divide the integral on the disc by $\omega_w$.

For \eqref{eq:trace} rotate $t$ so that the geodesic is a
real diameter. A simple pole of the differential gives
opposite integrals on the two semicircles. A term
$t^{-j}\dd t$ with $j>1$ has primitive $t^{1-j}/(1-j)$,
so either detour adds only a power of $\eta$ with no
constant. The holomorphic terms give $O(\eta)$. The two
detoured integrals are independent of the radius by Cauchy's
theorem. Their mean is therefore the finite part of the
integral with $|t|<\eta$ omitted.

\begin{proof}[Proof of Lemma~\ref{lem:localCT}]
For fixed $T$ put $x=s^2$. The radial computation above
expresses the inner finite part as
\[
 \CT_{\lambda=0}\frac12
 \int_0^{R^2} x^{\lambda-k}(1-x)^{2k-2}
              Q_k\left(\frac{ATx}{(1-x)^2}\right)\dd x .
\]
We first take $\Re\lambda>k-1$. Interchanging the two
integrals in the Mellin transform of $Q_k$ gives
$\Gamma(k+u)/(u\Gamma(k))$ for $\Re u>0$.
On a line $0<\Re u<\Re\lambda+1-k$, Mellin inversion
therefore has integrand
\[
 \frac{\Gamma(k+u)(AT)^{-u}}{2u\Gamma(k)}
 \int_0^{R^2}x^{\lambda-k-u}(1-x)^{2k-2+2u}\dd x .
\]
Shift the line to $\Re u=\Re\lambda+1/2$. Subtract the first
$k$ Taylor terms of $(1-x)^{2k-2+2u}$ at zero and integrate
them separately. We cross the poles $u=\lambda+1-k+j$,
$0\le j\le k-1$. Moving to the right gives the negative of
their residues, namely
\[
 \frac12\sum_{j=0}^{k-1}
  \left.\frac{(-1)^j\binom{2k-2+2u}{j}\Gamma(k+u)}
                   {u\Gamma(k)}(AT)^{-u}
                       \right|_{u=\lambda+1-k+j}.
\]
On the new line the Taylor remainder, including the power
of $x$, is bounded by $x^{-1/2}$ times a polynomial in
$1+|\Im u|$. The gamma factor gives exponential decay.
We can therefore continue to $\lambda=0$, using overlapping
fixed lines between $\Re\lambda$ and $\Re\lambda+1$.
At zero the new integral is $O(T^{-1/2})$.

After $\CT_{\lambda=0}$, the terms with $j<k-1$ have positive
powers of $T$ and vanish under $\FP_T$. In the last term
$u=\lambda$. The factor $1/u$ gives the derivative at zero
of the numerator, and $\FP_T$ discards the term in $\log T$.
The two logarithmic derivatives of $\Gamma(k+u)$ and
$\binom{2k-2+2u}{k-1}$ are $H_{k-1}-\gamma$ and
$2(H_{2k-2}-H_{k-1})$. The factor $A^{-u}$ contributes
$-\log A$. This proves the formula. In the reverse order,
$s\ge\eta>0$ gives exponential decay in $T$, so the result
is zero.
\end{proof}
\end{document}